\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage{url}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The Infinite Horizon Is Worst for the Two-Choice i.i.d. Prophet Inequality},
  pdfauthor={Yiheng Fang}
}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\title{The Infinite Horizon Is Worst for the Two-Choice i.i.d. Prophet Inequality}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
In the two-choice i.i.d. prophet problem, an online decision maker selects at most two rewards from a known distribution and competes with the sum of the two largest observations. We prove that the optimal worst-case ratio at every finite horizon is strictly larger than its infinite-horizon limit. The coefficient of the inverse-horizon correction is \(1-\beta_2\) times the minimum initial Bellman field over normalized Poisson extremizers, where \(\beta_2\) is the limiting ratio. At finite horizons, an optimal quantile policy touches the offline coverage benchmark at each tail rate of an extremizing law. The tangent at the largest contact lets us bound the online Euler surplus and the offline binomial-to-Poisson surplus together. This comparison gives a gap of at least \(1/(100n)\) from horizon \(17{,}501\) onward. Exact arithmetic certificates cover all shorter horizons. Compactness for varying near-minimizers and an offline-matched discretization of each limiting extremizer give the sharp expansion.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction.}
Sequential allocation problems with a small inventory require a decision on each offer before the next one is known. Even with a known reward law, an optimal stopping policy must trade an immediate reward against the value of preserving capacity. Prophet inequalities measure the cost of this constraint against a benchmark that observes every reward before choosing. For i.i.d.\ offers, the worst-case law may vary with the horizon. Thus a limit for a fixed reward law cannot resolve which horizon gives the weakest uniform guarantee.

Let \(F\) be a law on \([0,\infty)\) with finite positive mean. Write \(V_j(m;F)\) for the optimal expected sum from at most \(j\) irrevocable selections among \(m\) successive i.i.d.\ offers, and \(H_k(n;F)\) for the expected sum of the \(k\) largest offers. For integers \(n\ge k\ge1\) put
\[
\gamma(k,n)=\inf_F \frac{V_k(n;F)}{H_k(n;F)}.
\]
In the continuous-time model, marks from a known finite-support law on \((0,\infty)\) arrive over \([0,1]\) at a positive homogeneous Poisson rate. The player sees times and marks as they arrive. Write \(\beta_k\) for the infimum, over the rate and mark law, of the optimal expected \(k\)-selection sum divided by the expected sum of the largest \(\min(k,N)\) marks, where \(N\) is the arrival count.

Jiang, Ma, and Zhang \cite[Section 1.2]{JiangMaZhang} ask whether the infimum over horizons equals the limiting worst-case ratio. They settle the horizon identity for one choice. With two choices, partitioning a long sequence into short groups can put both of the prophet's selections in the same group. Poissonization controls the online value, but changes the offline value as well. The comparison therefore depends on how the two changes balance at the worst-case law.

\begin{theorem}[Strict separation and the sharp correction]\label{thm:main}
For every integer \(n\ge2\), \(\gamma(2,n)>\beta_2\), and for \(n\ge17{,}501\),
\(\gamma(2,n)\ge\beta_2+1/(100n)\). In particular,
\[
\inf_{n\ge2}\gamma(2,n)=\lim_{n\to\infty}\gamma(2,n)=\beta_2.
\]
Let \(\mathscr S\) denote the generalized Poisson profiles with offline value one and online value \(\beta_2\), as defined in Section~\ref{sec:profiles}. Then \(\mathscr S\ne\varnothing\) and
\begin{equation}\label{eq:maincoef}
\lim_{n\to\infty}n\bigl(\gamma(2,n)-\beta_2\bigr)
=(1-\beta_2)\min_{(x,D)\in\mathscr S}
  \left(D+\int_0^\infty x(y)\,dy\right)
>\beta_2(1-\beta_2).
\end{equation}
The minimum is attained.
\end{theorem}

The comparison with the infinite-horizon limit remains open for \(k\ge3\). Adjacent-horizon monotonicity for \(k=2\) also remains open. The qualitative fixed-capacity limit and an equivalent characterization are due to the October 2026 candidate \cite[Theorem 2]{PoissonCandidate}. The following transfer estimate quantifies one direction of that limit.

\begin{theorem}[Fixed-capacity transfer]\label{thm:transfer}
For fixed \(k\ge1\), \(\lim_{n\to\infty}\gamma(k,n)=\beta_k\). For every \(n\ge\max(k,2)\),
\[
\gamma(k,n)\ge\frac{\beta_k}{1+(k+1)/(n-1)}.
\]
For \(k=2\) and \(n\ge80\), the denominator can be replaced by \(1+2/(3n)\).
\end{theorem}

The characterization in \cite[Theorem 2]{PoissonCandidate} takes an infimum over decreasing step profiles. Given a finite positive mark law with rates \(\lambda_i\) at values \(v_i\), sort the \(v_i\) in decreasing order and give \(v_i\) an interval of length \(\lambda_i\). A uniform coordinate on the resulting interval generates the same mark law at the total rate. Conversely, the positive step widths of a step profile are exactly the rates of a marked Poisson process. Both formulations have Bellman field \(\sum_i\lambda_i(v_i-z)^+\) at threshold \(z\) and the same offline layer integral. This identifies the variational constants. Appendix~\ref{app:transfer} proves the transfer bounds and gives a coupling proof of convergence.

Jiang, Ma, and Zhang \cite{JiangMaZhang} derive an occupancy formulation for finite horizons, which supplies the universal coverage policy used below. Brustle, Perez-Salazar, and Verdugo \cite{BrustleEtAl} give a finite-horizon characterization and asymptotic lower bounds via a nonlinear system. Molina et al.\ \cite[Propositions 5.4--5.5]{MolinaEtAl} analyze a related boundary-value problem and reduce finite-support laws to Bellman thresholds. Kong and Murthy \cite{KongMurthy} characterize large-horizon ratios with a fixed law through its extreme-value index. The horizon comparison here comes from the contact geometry of extremizing laws and applies when the law varies with \(n\).

We first cap the ordinary rewards and represent the removed tail by a rare-reward term. At finite optimality the coverage inequality is tight at all ordinary tail rates. Above the largest contact, every remaining selection is forced by the number of offers left. This identifies the tangent at that contact and yields an explicit positive margin after subtracting the offline loss from the online Euler surplus. Exact coverage and a strict Poisson upper witness complete the comparison at the remaining horizons. For the sharp coefficient, the same two sources of error enter a lower bound along varying near-minimizers and a matching upper bound obtained by discretizing each fixed limiting extremizer.

\section{Bellman fields and generalized profiles.}\label{sec:profiles}
For real \(z\), write \(z^+=\max(z,0)\). Define
\[
B_{n,k}(q)=\mathbb E\min\{\operatorname{Bin}(n,q/n),k\},
\qquad P_k(q)=\mathbb E\min\{\operatorname{Pois}(q),k\}.
\]
The respective domains are \([0,n]\) and \([0,\infty)\). In all two-choice arguments we abbreviate \(B=B_{n,2}\), \(P=P_2\), \(\gamma=\gamma(2,n)\), and \(\beta=\beta_2\). Integration over reward layers \(y>0\) expresses each expected top-two sum as the integral of the corresponding count kernel. In particular,
\[
 B(q)=2-(1-q/n)^{n-1}(2+q-2q/n),\qquad
 P(q)=2-(2+q)e^{-q}.
\]

A generalized finite profile consists of a bounded nonnegative mark \(Y\) and a number \(D\ge0\). Put \(x(y)=n\Pr(Y>y)\) and \(G(z)=D+\int_z^\infty x(y)\,dy\) for \(z\ge0\). Its offline value is \(\widehat H_n=D+\int_0^\infty B(x(y))\,dy\). Write \(\widehat V_j(m)\) for its online value with \(m\) remaining offers and \(j=1,2\) slots. With \(\widehat V_0(m)=\widehat V_j(0)=0\), it satisfies
\begin{equation}\label{eq:H1}
\widehat V_j(m+1)=\widehat V_j(m)+
 \frac{G(\widehat V_j(m)-\widehat V_{j-1}(m))}{n}.
\end{equation}
These are limits of the ordinary values upon independently replacing each offer \(Y\) by \(L\) with probability \(D/(nL)\) and taking \(L\to\infty\). Thus every profile with positive benchmark has ratio at least \(\gamma\).

The cap reduction for an ordinary law takes \(c=V_1(n-1;F)\), \(Y=\min(X,c)\) for \(X\sim F\), and \(D=n\mathbb E(X-c)^+\). Every Bellman threshold before the end is at most \(c\), so the reduction preserves the online value. The offline value increases by \(\int_c^\infty [q(y)-B(q(y))]\,dy\), where \(q(y)=n\Pr(X>y)\). For \(n\ge3\) and a nonconstant bounded law, \(c\) is bounded by the expectation of the maximum of \(n-1\) draws. That maximum is bounded away from the essential supremum with positive probability, so \(c\) is strictly below the supremum. At every nonzero rate above \(c\), \(q-B(q)=\mathbb E(\operatorname{Bin}(n,q/n)-2)^+>0\). Therefore the generalized construction gives a strictly smaller ratio in that case. Molina et al.\ \cite[Proposition 5.5 and Section 8.15]{MolinaEtAl} use threshold support reduction to identify a finite-support infimum. The strict cap inequality shows why literal attainment by a bounded ordinary law would fail here. The rare-reward parameter makes it possible to attain the same infimum in the generalized class.

A generalized Poisson profile has \(D\ge0\) and a right-continuous nonincreasing tail rate \(x(y)\ge0\), finite at each \(y>0\) and zero above a finite bound. Its offline value is \(\mathcal H=D+\int_0^\infty P(x(y))\,dy\). To define its online trajectory \(u_j(t)\), use the shifted ordinary tail \(y\mapsto x(a+y)\) for \(a>0\) with an independent mark of value \(L\) and rate \(D/L\). First let \(L\to\infty\), then \(a\downarrow0\). The field for a positive threshold in the limit is \(G(z)\), and the limiting equations are \(u'_j(t)=G(u_j(t)-u_{j-1}(t))\) whenever both thresholds are positive, with \(u_0=0\) and \(u_j(0)=0\). Denote \(u_j(1)\) by \(\mathcal U_j\). The limits and the inequality \(\mathcal U_2\ge\beta\mathcal H\) follow from Appendix~\ref{app:profiles}. A profile is normalized if its offline value is one.

\section{Finite minimizers and the large-horizon comparison.}\label{sec:finite}
\begin{theorem}[Finite attainment and contacts]\label{thm:finite}
For every integer \(n\ge3\), the infimum \(\gamma\) is attained by a normalized generalized finite profile. Every such profile has \(D>0\), \(\Pr(Y=0)>0\), and at most \(2n-4\) positive ordinary marks. Each positive mark equals a reachable Bellman threshold \(\widehat V_j(m)-\widehat V_{j-1}(m)\), with \(1\le m\le n-2\) for \(j=1\) and \(2\le m\le n-1\) for \(j=2\). Its largest tail rate \(x_0=x(0)\) satisfies \(0<x_0<n\), and with \(\alpha=x_0/n\) it is given by
\begin{equation}\label{eq:Q1}
 (1-\alpha)^{n-1}\bigl(1+(n-1)\alpha\bigr)
 =\frac{2(1-\gamma)}{(n-2)\gamma}.
\end{equation}
For \(n\ge5000\) and \(\gamma\le21/25\), \(G(0)<6\) and
\(x(y)\le(6/5)\log(315/y)\) for \(0<y\le1\).
\end{theorem}
\subsection{Attainment.}\label{sec:attain}
Choose a sequence at this fixed \(n\) with ratios tending to \(\gamma(2,n)\). Apply the cap and normalization in Section~\ref{sec:profiles}. The reduced ratios lie between \(\gamma(2,n)\) and the original ratios. The reduced marks are supported in \([0,1]\) and the normalized \(D\) are in \([0,1]\), since the cap and \(D\) are each at most the reduced one-choice value. Extract a convergent subsequence in \(D\) and in the tail at every positive rational argument. Monotonicity gives convergence at all continuity points of the right-continuous extension of the limiting tail, as in Appendix~\ref{app:compact}. The exceptional set is countable, and the tails are bounded by \(n\). Dominated convergence gives convergence of the offline values and convergence of the stop-loss fields uniformly on nonnegative thresholds, since the sup error is bounded by the difference in \(D\) plus the integral of the absolute tail error. Continuity of the finite number of Bellman steps gives convergence of the online values. The limit therefore attains the normalized ratio.

We have \(0<\gamma(2,n)<1\). The lower bound follows by accepting the first two offers and bounding the offline sum by the sum of all \(n\) offers, which gives \(2/n\). For the strict upper bound, use the law uniform on \(\{0,1,2\}\). Conditional on first observing \(1\), any decision has positive expected regret. With acceptance, there is positive probability of at least two later \(2\)'s, and the regret is at least one on that event. With rejection, the event of all zeros later also has positive probability and regret one. Independence makes the conditional lower bound on expected regret uniform over the first decision. A deterministic law gives ratio one. The strict cap inequality in Section~\ref{sec:profiles} excludes every normalized minimizer with \(D=0\).

\subsection{Quantile coverage.}\label{sec:coverage}
The finite coverage formulation is the occupancy linear program of Jiang, Ma, and Zhang~\cite[Theorem 4.4 and equation (25)]{JiangMaZhang}, with quantiles and acceptance masses rescaled by \(n\). We use its forced-fill version below. Given an observation \(v\), draw an independent \(U\) uniformly on \((0,1)\) and use the scaled tail coordinate \(n[\Pr(X>v)+U\Pr(X=v)]\). These coordinates are uniform on \((0,n)\), and \(\{X>y\}\) is the interval below \(n\Pr(X>y)\) up to null sets. The layer integral of \(W\) is therefore the policy value.

A policy selects below cutoffs \(q_{i,j}\in[0,n]\) at index \(0\le i<n\) with \(j\in\{1,2\}\) slots available. Denote the occupation probability by \(p_{i,j}\) and set \(\alpha_{i,j}=p_{i,j} q_{i,j}\). The feasible pairs \((p,\alpha)\) form a compact convex polytope. Initialize \(p_{0,2}=1,p_{0,1}=0\), impose \(0\le\alpha_{i,j}\le n p_{i,j}\), and set
\[
p_{i+1,2}=p_{i,2}-\alpha_{i,2}/n,\qquad
p_{i+1,1}=p_{i,1}+(\alpha_{i,2}-\alpha_{i,1})/n .
\]
Require \(\alpha_{i,j}=n p_{i,j}\) whenever \(n-i\le j\). This last rule forces two selections almost surely, and preserves the availability of an optimal threshold policy for every bounded nonnegative reward law. Indeed, at the first encounter with as many remaining offers as slots, taking all the remaining observations weakly improves the sum over any policy that may decline some of them. Recover the cutoffs by \(q_{i,j}=\alpha_{i,j}/p_{i,j}\) for positive occupation and choose them arbitrarily otherwise. The layer coverage is
\[
W(x)=\frac1n\sum_{i,j}\min(\alpha_{i,j},p_{i,j} x).
\]
It is continuous and concave in \((p,\alpha)\) for fixed \(x\), and continuous, piecewise linear and concave in \(x\) for fixed policy.

There is such a policy with \(W(x)\ge\gamma(2,n) B_{n,2}(x)\) for all \(x\in(0,n]\). To prove this, fix any finite list \(x_1,\ldots,x_b\) in \((0,n]\). The downward closure in \(\mathbb R^b\) of all vectors \((W(x_i)/B_{n,2}(x_i))_{i=1}^b\) is convex by concavity and closed by compactness and continuity. If it excludes the vector \(g\) with all coordinates \(\gamma(2,n)\), take a point \(z\) in the closure closest to \(g\). A closest point exists by minimizing on a sufficiently large compact ball. For every point \(u\) in the closure, differentiating the squared distance to \(g\) along the segment from \(z\) to \(u\) gives \((g-z)\cdot(u-z)\le0\). Thus \(\lambda=g-z\) satisfies \(\lambda\cdot u\le\lambda\cdot z<\lambda\cdot g\). Each coordinate of \(\lambda\) is nonnegative by applying the inequality to points obtained from \(z\) by decreasing only that coordinate. Normalize the sum of its coordinates to one.

The reward with decreasing quantile function \(v(s)=\sum_i \lambda_i\mathbf1_{\{s<x_i\}}/B_{n,2}(x_i)\) has offline value one. Its online value equals \(\sup_\pi\sum_i\lambda_i W^\pi(x_i)/B_{n,2}(x_i)\), since an optimal reward threshold policy is a quantile cutoff policy and forced selections can be imposed. This value is at most \(\lambda\cdot z<\gamma(2,n)\) by the preceding inequality with the normalized \(\lambda\), a contradiction. Thus the closed policy constraints have the finite intersection property in the compact polytope. A policy exists satisfying all of them.

\subsection{Contact with the benchmark.}\label{sec:touch}
Fix one universal policy from Section~\ref{sec:coverage} and a normalized generalized minimizing profile. The right derivative \(W'_+(0)\) exists, and \(W'_+(0)\ge\gamma(2,n)\) by \(B_{n,2}'(0)=1\). When this policy is evaluated on the finite rare-reward approximations with mark \(L\) and probability \(D/(nL)\), its rewards converge to
\[
D W'_+(0)+\int_0^\infty W(x(y))\,dy .
\]
The ordinary part converges by bounded convergence over the fixed support interval. The part above that interval is the interval length times \(W(D/L)\), tending to \(D W'_+(0)\). The displayed expression is at least \(\gamma(2,n)\widehat H_n\) by coverage, and at most \(\widehat V_2(n)\) by convergence of the optimal finite values in Section~\ref{sec:profiles}. The two bounds coincide. Hence the policy is optimal in the limit, \(W'_+(0)=\gamma(2,n)\) since \(D>0\), and \(W(x(y))=\gamma(2,n)B_{n,2}(x(y))\) for every \(y>0\). For the last statement, the nonnegative integrand difference vanishes almost everywhere and is right-continuous.

Put \(\Psi=W-\gamma(2,n) B_{n,2}\). It is strictly convex on each linear piece of \(W\) in \((0,n)\), since \(B_{n,2}''(x)<0\) for \(0<x<n\) when \(n\ge3\). This curvature follows by differentiating \(B_{n,2}'(x)=\Pr(\operatorname{Bin}(n-1,x/n)\le1)\), giving derivative \(-[(n-1)(n-2)/n](x/n)(1-x/n)^{n-3}\). Since \(\Psi\ge0\), there is at most one zero per open linear piece. A downward kink of \(W\) in \((0,n)\) cannot be a zero, because at a local minimum the left derivative must be nonpositive and the right derivative nonnegative, while there the left derivative is strictly larger. Thus every interior zero \(s\) satisfies both \(W(s)=\gamma(2,n)B_{n,2}(s)\) and \(W'(s)=\gamma(2,n) B_{n,2}'(s)\). Finally \(W(n)=2>2\gamma(2,n)\). Consequently the zero set of \(\Psi\) is finite and excludes \(n\). The right-continuous tail \(x(y)\) takes values in this finite zero set for every \(y>0\). The ordinary law has finitely many positive atoms and has positive probability at zero, since \(x(0+)<n\).

For a positive atom \(v\) let \(a=x(v)\) and \(b=x(v-)>a\). Both endpoints are zeros of \(\Psi\), as the tail is a finite-valued step function. If \(W\) were linear on \((a,b)\), strict convexity of \(\Psi\) there would force \(\Psi<0\) in this interval. Therefore some cutoff \(q_{i,j}\in(a,b)\) has \(p_{i,j}>0\). On the finite rare-reward approximations, the quantile interval of the atom \(v\) tends to \((a,b)\). At this index with this inventory the fixed policy then accepts and rejects the mark \(v\) with probabilities bounded away from zero conditional on \(v\), because the cutoff stays strictly inside the interval. The optimal finite Bellman threshold there converges to \(\widehat V_j(m)-\widehat V_{j-1}(m)\) at \(m=n-i-1\), by Section~\ref{sec:profiles}. If \(v\) differed from this limiting threshold, one of these two actions would incur a positive loss bounded away from zero for large \(L\). To see the implication for the total loss, at each reached state subtract the continuation value of the action taken from the larger of the two optimal action continuation values, including its immediate reward. The sum of the resulting nonnegative differences has expectation equal to the online optimum minus the policy reward, by cancellation of expected optimal continuation terms. The particular index and atom contribute a positive amount, since \(p_{i,j}\) is fixed and the atom probability converges to \((b-a)/n>0\). This contradicts optimality in the limit. Hence \(v\) is the stated limiting threshold.

With one slot the first index has zero occupation and the last threshold is zero. With two slots the thresholds for \(m=0,1\) are zero by \eqref{eq:H1}. This leaves at most \(2n-4\) threshold positions for positive ordinary marks. The finite marginal inequalities in Appendix~\ref{app:equalmean} hold for the limiting generalized values by their finite law approximation. In particular the two-slot threshold at \(m\ge1\) is at most the one-slot threshold at \(m-1\). Therefore all the possible positive ordinary marks are at most \(\widehat V_1(n-2)\), as claimed.

\subsection{The tangent at the largest contact.}\label{sec:tangent}
Take the universal forced-fill policy in Section~\ref{sec:finite}. Let \(q_{i,j}\) and \(p_{i,j}\) be its scaled quantile cutoffs and inventory probabilities at offer \(i\), where \(0\le i<n\), \(j\in\{1,2\}\). It selects exactly two offers. Its coverage curve \(W\) satisfies \(W(x_0)=\gamma B_{n,2}(x_0)\) and \(W'(x_0)=\gamma B_{n,2}'(x_0)\). Indeed, \(x_0<n\) by Section~\ref{sec:finite} and \(x_0>0\) because the generalized profile consisting only of the rare reward has ratio one, whereas \(\gamma<1\). The tail of the finite-support ordinary law equals \(x_0\) throughout some positive-length interval just above zero. Thus \(x_0\) is an interior contact, where no positive-occupation cutoff equals \(x_0\).

Write \(v_j(m)=\widehat V_j(m)\), \(v_0(m)=0\), \(d_j(m)=v_j(m)-v_{j-1}(m)\) for \(0\le m\le n\), and \(T_{m,j}=G(d_j(m))\), with \(T_{m,0}=0\). In the policy, \(m=n-1-i\) is the number of offers remaining after the current offer. Since \(D>0\), \(d_1(m)>0\) for \(m\ge1\). We have \(d_2(0)=d_2(1)=0\), \(d_2(2)=(G(0)-G(d_1(1)))/n>0\), and \(d_2(m)\) is nondecreasing by the finite marginal inequality in Appendix~\ref{app:equalmean} and the approximation in Section~\ref{sec:profiles}. The strict inequality for \(d_2(2)\) holds because \(x_0>0\) and the positive ordinary support is finite, so the integral of \(x\) from zero to \(d_1(1)>0\) is positive.

At every reachable state with \(d_j(m)>0\), we have \(q_{i,j}\le x_0\). Otherwise the policy accepts zero ordinary marks with probability bounded away from zero in the rare-reward approximations of Appendix~\ref{app:profiles}. In those approximations the upper endpoint of the quantile interval of positive marks tends to \(x_0\). The Bellman threshold tends to \(d_j(m)>0\), so such acceptances have positive expected regret bounded away from zero by the continuation-value loss argument in Section~\ref{sec:touch}. This contradicts its equality at the minimizer. At the remaining states \(d_j(m)=0\), the coverage policy is forced to take every offer since \(m+1\le j\), so \(q_{i,j}=n\). Consequently every positive-occupation term with cutoff exceeding \(x_0\) has cutoff \(n\). The coverage formula then yields
\begin{equation}\label{eq:Q3}
2-W(x_0)=W(n)-W(x_0)=(n-x_0)W'(x_0).
\end{equation}
Substitute the two contact equations and use, for \(\alpha=x_0/n\),
\[
B_{n,2}(x_0)=2-(1-\alpha)^{n-1}(2+(n-2)\alpha),
\qquad
B_{n,2}'(x_0)=(1-\alpha)^{n-2}(1+(n-2)\alpha).
\]
Combining the last two terms as \(B_{n,2}(x_0)+(n-x_0)B'_{n,2}(x_0)\) gives \(2+(n-2)(1-\alpha)^{n-1}(1+(n-1)\alpha)\), which proves \eqref{eq:Q1}. Differentiation with respect to \(\alpha\) gives a strictly negative derivative for \(0<\alpha<1\).

Appendix~\ref{app:rates} proves the rate and initial-field bounds using this tangent and the exponential estimate in Appendix~\ref{app:elementary}. This completes the proof of Theorem~\ref{thm:finite}.

\subsection{A signed comparison of the online and offline changes.}\label{sec:signed}
Take an integer \(n\ge17501\), write \(h=1/n\), \(B=B_{n,2}\), \(P=P_2\) and \(\gamma=\gamma(2,n)\). If \(\gamma>21/25\), the claimed large-horizon bound follows from \(\beta<0.8371482\). In the rest of the proof assume \(\gamma\le21/25\). Take an attaining generalized finite profile with \(\widehat H_n=1\), as in Section~\ref{sec:finite}. Write \(x_0=x(0)\) and \(\mu=G(0)\). The floor calculation in Appendix~\ref{app:floor} gives \(\gamma\ge0.837\). In particular, \(D\le\gamma\), \(x\) vanishes above one, and
\begin{equation}\label{eq:R3}
x_0\le(28/25)\log(14n),\qquad h x_0^a\le\frac{14^a}{17501}\quad(a=1,2),
\qquad h(1+x_0)^2\le\frac{225}{17501}.
\end{equation}
The first bound follows from \eqref{eq:Q6}, since \(10n/[9(n-1)]\le28/25\). For the other bounds, the functions \([(28/25)\log(14n)]^a/n\) and \([1+(28/25)\log(14n)]^2/n\) are decreasing on this range by differentiation. The logarithm at the left endpoint is less than \(25/2\), using \(e>19/7\) by its Taylor sum through degree five, and \((19/7)^{25}>(14\cdot17501)^2\) by integer multiplication.

Write \(v_j(m)=\widehat V_j(m)\), \(v_0(m)=0\) and \(d_{mj}=v_j(m)-v_{j-1}(m)\). Let \(T_{mj}=G(d_{mj})\), with \(T_{m0}=0\). Set \(\Delta_{mj}=T_{mj}-T_{m,j-1}\ge0\). Then \(d_{m+1,j}=d_{mj}+h\Delta_{mj}\), \(T_{0j}=\mu\), and \(T_{m+1}=A(s_m)T_m\) for the column \(T_m=(T_{m1},T_{m2})^{\top}\), where \(s_{mj}\) are the secants in \eqref{eq:Q4} and
\[
A(q)=I+hJ(q),\qquad J(q)=\begin{pmatrix}-q_1&0\\q_2&-q_2\end{pmatrix}.
\]
Both thresholds are strictly increasing in \(m\) except \(d_{02}=d_{12}=0\). Indeed \(T_{m1}\ge D>0\), \(\Delta_{12}=G(0)-G(h\mu)>0\), and \(\Delta_{m+1,2}=(1-hs_{m2})\Delta_{m2}+hs_{m1}T_{m1}\) with \(hs_{m2}<1\).

Index the forced-fill universal coverage policy from Section~\ref{sec:coverage} by the number \(m\) of offers remaining after the current one. Replace each forced cutoff \(n\) by \(x_0\), and denote the resulting cutoffs by \(q_{mj}\) and the row of inventory probabilities by \(w_m\). Thus \(w_{n-1}=(0,1)\) and \(w_{m-1}=w_m A(q_m)\). The modified and original coverage curves coincide on \([0,x_0]\). In fact, they coincide there at each offer up to and including the penultimate one. On that offer the only forced state is the two-slot state, and replacing its cutoff changes the allocation of probability between one and two slots at the last offer while preserving their sum. The last-offer contribution at every level \(z\le x_0\) depends only on that sum, because both last cutoffs in the modified policy are \(x_0\).

On states with positive threshold and positive original occupation, optimality gives \(x(d_{mj})\le q_{mj}\le x(d_{mj}-)\). Either strict violation gives positive expected continuation regret in the rare-reward approximations, by the argument in Section~\ref{sec:touch}. Choose cutoffs in this interval at unreachable states with positive threshold. The only new reachable states can occur at the last offer and have zero threshold. At all zero thresholds use \(x_0\). At \(m=n\) set \(q_{nj}=x(d_{nj})\) for comparison only. Monotonicity and the strict increase of the positive thresholds give
\begin{equation}\label{eq:R4}
0\le q_{m+1,j}\le s_{mj}\le q_{mj}\le x_0,\qquad
\sum_{m=0}^{n-1}(q_{mj}-s_{mj})\le x_0.
\end{equation}
The flat step has \(s_{02}=q_{02}=q_{12}=x_0\). At strictly increasing steps \(x\) in the open interval between thresholds lies between \(q_{m+1,j}\) and \(q_{mj}\).

Let \(W^*(z)=h\sum_{m,j}w_{mj}\min(q_{mj},z)\) for \(z\ge0\), and let \(\sigma=w_{-1,1}+w_{-1,2}\), \(\rho=w_{-1,2}\), \(A_*= \sigma+\rho\). The total coverage is
\begin{equation}\label{eq:R5}
W^*(x_0)=W^*(\infty)=2-A_*=\gamma B(x_0).
\end{equation}
Fix a reward layer \(y>0\) with \(q=x(y)>0\), excluding the finitely many threshold values. For terms with positive occupation, \(d_{mj}<y\) is equivalent to \(q_{mj}\ge q\). Indeed, at the original reachable unforced terms a cutoff cannot equal the interior contact rate \(q\), by Section~\ref{sec:touch}. The threshold interval condition orders its cutoff on the required side of \(q\). Forced terms have zero threshold and \(q_{mj}=x_0\). Write
\begin{equation}\label{eq:R6}
L(y)=h\sum_{d_{mj}<y} w_{mj}=\gamma B'(q),\qquad
S(y)=h\sum_{d_{mj}<y} w_{mj}q_{mj}
=\gamma[B(x_0)-B(q)+qB'(q)] .
\end{equation}
For the first equality with the benchmark, use the left derivative of \(W^*\) at \(q\), which agrees with that of the original policy even when \(q=x_0\). The last equality subtracts the contribution of cutoffs below \(q\) from \eqref{eq:R5}.

Put \(K_n(z)=2-B(z)+(z-2)B'(z)\). The binomial formulas in Appendix~\ref{app:rates} give the exact identity
\begin{equation}\label{eq:R7}
K_n(z)=(1-h)(1-2h)z^2(1-hz)^{n-2}\qquad(0\le z\le x_0).
\end{equation}
For use below,
\begin{equation}\label{eq:R8}
|2n(B(z)-P(z))-zK_n(z)|\le 660h .
\end{equation}
To prove this, put \(L=(n-1)\log(1-hz)+z\) and \(A(z)=z-z^2/2\). Expand the logarithm through degree two, with remainder bounded in absolute value by \((hz)^3/[3(1-hz)]\). Since \(hz<1/100\) by \eqref{eq:R3}, this gives \(|L-hA(z)|\le h^2(z^2+z^3)/2\le h^2(1+z)^3/2\). Also \(|A(z)|\le(1+z)^2/2\), so \(|L|\le (3/5)h(1+z)^2<1/2\) by \eqref{eq:R3}. The exponential remainder satisfies \(|e^L-1-L|\le L^2\), so \(|e^L-1-hA(z)|\le h^2(1+z)^4\). In \(B(z)-P(z)=e^{-z}[(2+z)-(2+z-2hz)e^L]\) the first-order term is \(h z^3e^{-z}/2\). The remaining absolute error is at most \(3h^2(1+z)^5e^{-z}\), by \(2+z-2hz\le2(1+z)\) and \(2z|A(z)|\le (1+z)^5\). Also \(\widetilde L=(n-2)\log(1-hz)+z\) satisfies \(|\widetilde L|\le h(2z+z^2)\le h(1+z)^2\) by bounding the quadratic and higher logarithm terms by \((hz)^2/[2(1-hz)]\). Thus \(|(1-h)(1-2h)e^{\widetilde L}-1|\le2|\widetilde L|+3h\le5h(1+z)^2\). This bounds \(|zK_n(z)-z^3e^{-z}|\) by \(5h(1+z)^5e^{-z}\). The maximum of \((1+z)^5e^{-z}\) on \(z\ge0\) is \(5^5e^{-4}<60\) by differentiation and \(e>27/10\). Combining the two errors proves \eqref{eq:R8}.

For the Poisson model at the same rates and drift let \(\mathcal H=D+\int_0^1 P(x(y))\,dy\). Define
\[
R=h\sum_{m=0}^{n-1}\sum_{j=1}^2 w_{mj}q_{mj}\Delta_{mj},
\qquad I=2n\gamma(1-\mathcal H).
\]
Substitute \(T_{mj}=D+\int_{d_{mj}}^1 x(y)\,dy\), with the integral zero at thresholds above one. The drift contribution to \(R\) is \(D(1-\sigma)\) since \(h\sum_m w_{m1}q_{m1}=1-\sigma\). The ordinary layer contributes \(x(y)[S(y)-h\sum_{d_{m1}<y}w_{m2}q_{m2}]\). By \eqref{eq:R6}--\eqref{eq:R8},
\begin{equation}\label{eq:R9}
\begin{aligned}
R-I\ \ge\ &D(1-\sigma)+2h\sum_{m,j}w_{mj}(T_{mj}-D)
-h\sum_m w_{m2}q_{m2}(T_{m1}-D)\\
&-\gamma(2-B(x_0))(\mu-D)-660h .
\end{aligned}
\end{equation}
To bound the sums, define \(Z_m=w_m T_{m+1}\) for \(-1\le m\le n-1\), so \(Z_{-1}=\sigma\mu\) and \(Z_{n-1}=T_{n2}\). The difference \(Z_m-Z_{m-1}=h\sum_j w_{mj}(q_{mj}-s_{mj})\Delta_{mj}\) is nonnegative and sums to at most \(2h\mu x_0\) by \eqref{eq:R4}. As \(T_m\ge T_{m+1}\) coordinatewise, \(h\sum_m w_mT_m\ge\sigma\mu\). For the cross term,
\[
w_{m2} T_{m+1,2}-w_{m-1,2}T_{m2}
=h w_{m2}\{q_{m2}T_{m1}+(q_{m2}-s_{m2})\Delta_{m2}\}.
\]
Summing gives \(h\sum_m w_{m2}q_{m2}T_{m1}\le T_{n2}-\rho\mu\le (\sigma-\rho)\mu+2h\mu x_0\). We also have \(h\sum_m w_{m2}q_{m2}=1-\rho\) and \(h\sum_{m,j}w_{mj}\le1\). Substitute these bounds into \eqref{eq:R9}, then use \(A_*-\gamma(2-B(x_0))=2(1-\gamma)\) from \eqref{eq:R5}. The result is
\begin{equation}\label{eq:R10}
R-I\ge 2(1-\gamma)(\mu-D)-2h\mu x_0-660h .
\end{equation}
For a bound proportional to \(\mu\), use \(D\le T_{n2}\le(\sigma+2h x_0)\mu\). By \eqref{eq:Q1} and \(2+(n-2)\alpha\le2[1+(n-1)\alpha]\) at \(\alpha=x_0/n\), we have \(2-B(x_0)\le4(1-\gamma)/[(n-2)\gamma]\). Thus
\[
\sigma\le A_* \le 2(1-\gamma)\bigl(1+2/(n-2)\bigr)<327/1000
\]
by \eqref{eq:R5} and \(\gamma\ge0.837\). Because \(2h x_0<2/1000\) by \eqref{eq:R3}, this gives \(\mu-D>(671/1000)\mu\).

\subsection{The Euler error at the same rates.}\label{sec:euler}
Let \(v(t)\) be the piecewise linear interpolation of the finite values at \(t_m=mh\), and let \(u(t)\) be the Poisson Bellman trajectory at \((x,D)\). Their difference \(E(t)=v(t)-u(t)\) solves
\begin{equation}\label{eq:R11}
E'=J(b(t))E+\xi(t),\qquad
\xi_j(t)=T_{mj}-G(v_j(t)-v_{j-1}(t)),\quad t_m\le t<t_{m+1},
\end{equation}
where \(b_j(t)\in[0,x_0]\) is the secant rate between the two thresholds, with the right-tail rate at equality. The forcing is nonnegative since the finite thresholds are nondecreasing. For any measurable rate pair in \([0,x_0]^2\), the matrices propagating \(E'=J E\) forward are nonnegative with row sums at most one. For example, bounded rates give existence via the integral equation, and variation of constants in each of the two scalar triangular equations gives positivity. Applying the evolution to the all-ones vector gives a solution dominated by that vector by variation of constants, since \(J{\bf1}\le0\). It follows that \(E\ge0\) and is bounded in sup norm by \(\int_0^1\|\xi(t)\|_\infty dt\). On each cell we have, by \eqref{eq:R4},
\begin{equation}\label{eq:R12}
(t-t_m)q_{m+1,j}\Delta_{mj}\le\xi_j(t)
\le(t-t_m)q_{mj}\Delta_{mj}.
\end{equation}
In particular,
\begin{equation}\label{eq:R13}
n\int_0^1\|\xi(t)\|_\infty \,dt
\le\frac12\sum_{m,j}h q_{mj}\Delta_{mj}
\le\mu(1+h x_0).
\end{equation}
For the second inequality substitute \(s_{mj}\), use \(h s_{mj}\Delta_{mj}=T_{mj}-T_{m+1,j}\), and bound the remainder by \eqref{eq:R4}.

To control the secant rates without a lower bound on threshold speeds, write \(a_j(t)=v_j(t)-v_{j-1}(t)\), \(d_j(t)=u_j(t)-u_{j-1}(t)\) and \(k_0=(1-hx_0)^{-1}\). The Poisson Bellman equations give \(d_1'=G(d_1)\) and \(d_2'=G(d_2)-G(d_1)\). We prove
\begin{equation}\label{eq:R14}
d_j((t-h)^+)\le a_j(t)\quad(0\le t\le1),\qquad
a_j(t)\le d_j(k_0 t)\quad(0\le t\le1/k_0).
\end{equation}
At \(t_m\le t<t_{m+1}\), \(a_1'=T_{m1}\) and \(G(a_1(t))\in[(1-hx_0)T_{m1},T_{m1}]\) by monotonicity and the Lipschitz bound \(x_0\). Scalar comparison with equal initial values gives \(d_1(t)\le a_1(t)\le d_1(k_0 t)\), with the latter on its specified domain. In these comparisons, if an absolutely continuous subsolution exceeds a supersolution, the derivative of their difference is nonpositive almost everywhere on the set where it is positive, because the common scalar field is nonincreasing. The positive part starts at zero and stays zero. The same argument applies with a common time-dependent additive forcing.

For \(j=2\), \(a_2'(t)=\Delta_{m2}\). If \(t\ge h\), then \(t-h\le t_m\), so \(d_1(t-h)\le a_1(t_m)=d_{m1}\). Also \(G(a_2(t))\le T_{m2}\). Hence \(a_2'\ge G(a_2)-G(d_1(t-h))\). Comparison from \(h\), with \(a_2(h)\ge0=d_2(0)\), gives the lower bound. For \(0\le t<h\) it follows from \(a_2\ge0\). For \(t\le1/k_0\), \(d_1(k_0t)\ge a_1(t)\ge d_{m1}\) and \(G(a_2(t))\ge T_{m2}-hx_0\Delta_{m2}\). It follows that
\[
a_2'\le k_0[G(a_2)-G(d_1(k_0t))],
\]
which gives the upper bound by comparison from zero.

Put \(r_j(t)=x(d_j(t))\) on \([0,1]\) and \(r_j(t)=0\) for \(t>1\). The Poisson thresholds are nondecreasing by Appendix~\ref{app:ode}. By \eqref{eq:R14} both \(b_j(t)\) and \(x(a_j(t))\) lie between \(r_j(k_0t)\) and \(r_j((t-h)^+)\). This holds also at threshold coincidences with the specified convention for the secant. Extend \(q_{mj}\) to the function \(q_j(t)\) constant on each cell. The two endpoint rates of the bracket in \eqref{eq:R4} bound \(x(a_j(t))\) in each open cell, including the flat zero-threshold step. Thus \(\int_0^1 |x(a_j(t))-q_j(t)|\,dt\le hx_0\). In addition,
\[
\int_0^1 [r_j((t-h)^+)-r_j(k_0t)]\,dt
\le h x_0+(1-1/k_0)\int_0^1 r_j(t)\,dt\le h(1+x_0)x_0.
\]
The first bound uses a translation in the first integral and a dilation in the second with the zero extension. Combining the two bounds yields
\begin{equation}\label{eq:R15}
\int_0^1 |b_j(t)-q_j(t)|\,dt\le h(2+x_0)x_0 .
\end{equation}

Let \(w_b(t)\) be the row \((0,1)\) propagated from time one back to \(t\) by the adjoint of \(J(b)\), so \(E_2(1)=\int_0^1 w_b(t)\xi(t)\,dt\). Replacing \(b\) by \(q\) changes this row in \(\ell^1\) by at most \(3h(2+x_0)x_0\), by \eqref{eq:R15}, variation of constants for the difference of the two evolutions, and \(\|J(b)-J(q)\|_\infty\le |b_1-q_1|+2|b_2-q_2|\). The adjoint evolution contracts in row \(\ell^1\), since its matrix is nonnegative with row sums at most one. The adjoint with \(q\) at the end of cell \(m\) differs from \(w_m\) by at most \(2h x_0^2\). Indeed, exact propagation through a full cell uses \(e^{hJ(q_m)}\) in place of \(I+hJ(q_m)\). The integral Taylor remainder has matrix norm at most \(h^2\|J(q_m)\|_\infty^2/2\). Telescoping the difference of products across at most \(n\) cells gives the bound since both factors are contractions. A partial cell adds at most \(2h x_0\). Hence
\begin{equation}\label{eq:R16}
\|w_b(t)-w_m\|_1\le 5h x_0^2+8h x_0
\le 1092/17501 < 63/1000
\qquad(t_m\le t<t_{m+1}).
\end{equation}

In the integral for \(2nE_2(1)\), \eqref{eq:R13} and \eqref{eq:R16} bound the cost of replacing \(w_b(t)\) by \(w_m\) by \(2\mu(1+h x_0)(63/1000)<(127/1000)\mu\). By \eqref{eq:R12} and \eqref{eq:R4}, the integral with \(w_m\) is at least \(R-2h\mu x_0\). Combining with \eqref{eq:R10}, \(1-\gamma\ge4/25\), \(\mu-D>(671/1000)\mu\), and \(4h x_0<4/1000\), gives
\begin{equation}\label{eq:R17}
2nE_2(1)-I>
\Big[(8/25)(671/1000)-4/1000-127/1000\Big]\mu-660/17501>3/100.
\end{equation}
The final rational inequality uses \(\mu\ge\gamma\ge0.837>5/6\), since \(T_{m2}\le\mu\).

We have \(E_2(1)=\gamma-u_2(1)\), and \(\beta\mathcal H\le u_2(1)\) by the generalized Poisson approximation in Appendix~\ref{app:ode}. Also \(0<\mathcal H\le1\), since \(B\ge P\) on \([0,n]\) by the Bernoulli-to-Poisson capped-count comparison in \eqref{eq:H8}, and \(D>0\). The strict inequality just proved gives \(\gamma\mathcal H-u_2(1)>1/(100n)\). Dividing by \(\mathcal H\) proves the large-horizon bound in Theorem~\ref{thm:main}.

\section{Exact certificates for the finite horizons.}\label{sec:certificates}

\begin{theorem}[Certified bounds]\label{thm:cert}
The limiting ratio satisfies \(0.83707\le\beta<0.8371482\). For every integer \(2\le n\le17{,}500\), the corresponding entry of Table~\ref{tab:ranges} is a lower bound on \(\gamma(2,n)\). For every integer \(n\ge2\), \(\gamma(2,n)\ge0.837\).
\end{theorem}

\begin{table}[ht]
\caption{Finite coverage certificates. The last row is a separate floor computation used in the large-horizon proof.}\label{tab:ranges}
\centering\small
\begin{tabular}{@{}rrrl@{}}
\toprule
Horizon range & Lower bound & Mesh denominator & Cutoff table \\
\midrule
\(2\)--\(97\) & \(0.8391\) & \(100\) & 24 midpoint knots \\
\(98\)--\(2800\) & \(0.83718\) & \(200\) & 48 midpoint knots \\
\(2801\)--\(3300\) & \(0.837172\) & \(400\) & 48 midpoint knots \\
\(3301\)--\(3330\) & \(0.837172\) & \(800\) & 48 midpoint knots \\
\(3331\)--\(4213\) & \(0.837172\) & \(1600\) & refined 48 midpoint knots \\
\(4214\)--\(4216\) & \(0.837172\) & \(16000\) & refined 48 midpoint knots \\
\(4217\)--\(5200\) & \(0.837172\) & \(16000\) & 150 blocks at \(5200\), first multipliers \\
\(5201\)--\(5373\) & \(0.837172\) & \(16000\) & 150 blocks at \(5200\), second multipliers \\
\(5374\)--\(6200\) & \(0.837149\) & \(16000\) & 150 blocks at \(5200\), second multipliers \\
\(6201\)--\(10000\) & \(0.837149\) & \(16000\) & block table at \(9000\) \\
\(10001\)--\(17500\) & \(0.8371482\) & \(16000\) & block table at \(16000\) \\
\midrule
\(2801\)--\(7971\) & \(0.837\) & \(200\) & 48 midpoint knots (Appendix~\ref{app:floor}) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Finite coverage.}
For a horizon \(n\), let \(p_{i,j}\) be the probability of \(j\) slots before offer \(i\) and \(q_{i,j}\) its quantile cutoff. The layer coverage is \(W(z)=n^{-1}\sum_{i,j}p_{i,j}\min(q_{i,j},z)\). A bound \(W(z)\ge cB(z)\) throughout \([0,n]\) gives \(\gamma(2,n)\ge c\) by the layer integral. The exact cutoff schedules are formed from rational midpoint interpolation or block averaging. The 24-knot table is based on the policy in \cite{PoissonCandidate}. The archived tables fix all coefficients and the checker specifies the interpolation, forced end states, and multiplier sets.

Set \(S=10^{15}\). Each chosen cutoff is the integer cutoff divided by \(S\), and each inventory mass is rounded down on the same scale. The transitions are the nonnegative recursions of Section~\ref{sec:coverage}. As rounding therefore preserves lower bounds, the scaled sum of cutoff contributions gives a lower coverage \(\underline W\). If \(|B''|\le M\) on a test interval \([a,b]\), the excess of \(B\) above its chord is at most \(M(b-a)^2/8\). Differentiating the binomial kernel gives \(-B''(z)\le\min(1,z)\). For the bounds on the interval one takes \(M=\min(1,b)\). At both endpoints the checker compares \(\underline W-c\overline B\) against \(M(b-a)^2/8\) by integer cross multiplication, where \(\overline B\) is an upper bound from a downward evaluation of the binomial deficit. This also bounds the error with target \(c\le1\). Concavity of \(W\) supplies the interval comparison. Failed chord tests subdivide the interval on the specified mesh. At the origin the check at \(1/G_{\mathrm m}\), for mesh denominator \(G_{\mathrm m}\), uses \(B(z)\le z\) and concavity. Above 20 it uses \(B(z)\le2\) and monotonicity. For \(n\le20\) the domain ends at \(n\), and at \(n=2\) both offers are selected. Appendix~\ref{app:floor} gives the integer recursions and the Poisson lower policy used for the uniform floor.

\paragraph{A strict Poisson upper witness.}
The archived witness has 115 positive marks with rational rates and a rare-reward term. It bounds the online value from above by upward-rounded explicit Euler steps with step size \(1/2{,}000{,}000\). To see that this gives an upper bound, start both exact and Euler values at zero. Along the exact trajectory, the Bellman fields decrease in time, so the exact increment is no larger than the forward step at the exact starting value. The total ordinary rate is below the reciprocal of the step size, so the Euler map is monotone by its nonnegative secant matrices. Upward integer rounding preserves domination at each step. The resulting upper bound is
\[
U^+=1253972036488489/10^{15}.
\]
The offline lower bound \(H^-\) uses the exact rational layer sum with \(P(z)=2-(2+z)e^{-z}\), replacing \(e^{-z}\) with its even Taylor polynomial of degree 64, an upper bound by the Taylor remainder formula. The checker verifies \(cH^--U^+>0\) with \(c=8371482/10^7\). In fact, \(\lfloor 10^{15}(cH^--U^+)\rfloor=103536373\). Thus \(U^+/H^-<c\) as an exact comparison, including at the target for horizons \(10{,}001\) through \(17{,}500\). The generalized Poisson approximation in Appendix~\ref{app:ode} gives \(\beta\le U^+/H^-\).

\paragraph{Reproduction.}
The supplementary archive \texttt{certificate.zip} contains the frozen cutoff and witness tables, the C++17 and Python sources, and the expected output. From its extracted directory, \texttt{python replay.py} verifies the input hashes, builds the checker from source, runs all comparisons, and reports \texttt{ALL CHECKS PASSED}. It requires Python 3.10 or later and a C++17 compiler supporting signed 128-bit integers. A passing run checks every horizon in Table~\ref{tab:ranges}.

The floor and the Poisson lower bound follow from Appendix~\ref{app:floor}. Together with the strict upper witness, the first eleven rows of Table~\ref{tab:ranges} give \(\gamma(2,n)>\beta\) through \(17{,}500\). Section~\ref{sec:euler} covers all larger integers. Theorem~\ref{thm:transfer} then identifies the infimum with the limit.
\section{The sharp inverse-horizon coefficient.}\label{sec:sharp}

\subsection{The two bounds on the infimum.}
Appendix~\ref{app:compact} proves that after capping and normalizing, sequences with ratios tending to \(\beta\) have subsequential generalized Poisson limits in \(\mathscr S\). Appendix~\ref{app:allsharp} proves the converse. In these profiles \(c=\mathcal U_1\), \(0<D<1\), and the tail is continuous and strictly decreasing on \((0,c)\), vanishes on \([c,\infty)\), and is at most \(K(1+\log(1/y))\) on \(0<y\le1\) for some finite \(K\). The threshold and variation arguments are in Appendices~\ref{app:log} and \ref{app:variations}.

Fix \((x,D)\in\mathscr S\) and put \(d_j(t)=u_j(t)-u_{j-1}(t)\), \(T_j(t)=G(d_j(t))\), and \(r_j(t)=x(d_j(t))\). At \(t>0\) both thresholds are positive. Let \(w=(w_1,w_2)\) solve the backward equations \(w'_2=r_2w_2\) and \(w'_1=r_1w_1-r_2w_2\), with \(w(1)=(0,1)\). The logarithmic bound and the lower threshold bound \(d_j(t)\ge b_0t^2\) give integrable rates and absolute continuity of the weights and fields up to zero. Define
\begin{equation}\label{eq:coeffintegral}
a(x,D)=\frac12\int_0^1\sum_{j=1}^2 w_jr_jd_j'\,dt
       -\frac{\beta}{2}\int_0^\infty x(y)^3e^{-x(y)}\,dy .
\end{equation}
The two terms measure the online discretization surplus and the offline change.

For the upper bound, at each \(n\) test this fixed profile using \(z_n=B^{-1}(P(x))\) as the finite tail rate and keep \(D\) fixed. Its offline value is exactly one. The calibrated expansion \eqref{eq:H11} and coefficient identity \eqref{eq:H12} give \(\widehat V_2(n)=\beta+a(x,D)/n+o(1/n)\). Ordinary rare-reward approximations imply \(\gamma\le\widehat V_2(n)\), so
\begin{equation}\label{eq:K1}
\limsup_{n\to\infty}n(\gamma(2,n)-\beta)\le a(x,D)
\qquad ((x,D)\in\mathscr S).
\end{equation}

For the lower bound, take a sequence of horizons realizing the liminf, finite by Theorem~\ref{thm:transfer} and \eqref{eq:K1}. Choose ordinary laws within \(n^{-2}\) of the optimal worst-case ratio. Their ratios tend to \(\beta\). The capped and normalized profiles have \(\widehat H_n=1\) and \(\widehat V_2(n)\le\gamma(2,n)+n^{-2}\). Extract a subsequence with limit \((x_*,D_*)\in\mathscr S\). In Appendix~\ref{app:vary}, the same-rate Poisson comparison discards only nonnegative online Euler defects near time zero, then propagates the remaining defects by the limiting adjoint. The offline difference converges by dominated convergence on the full domain. Thus \eqref{eq:I7} yields
\begin{equation}\label{eq:K2}
\liminf_{n\to\infty}n(\gamma(2,n)-\beta)\ge a(x_*,D_*).
\end{equation}
Taken together, \eqref{eq:K1} and \eqref{eq:K2} prove convergence and show that the minimum of \(a\) is attained by the extracted profile.

\subsection{Evaluation by boundary values.}\label{sec:boundary}
Fix a profile in \(\mathscr S\) and write \(c=\mathcal U_1\). The variation identities in Appendix~\ref{app:variations} give
\[
L(y):=\int_0^1\sum_{j=1}^2 w_j(t)\mathbf1_{\{d_j(t)<y\}}\,dt
=\beta P'(x(y))\quad(0<y<c),\qquad
\int_0^1(w_1+w_2)\,dt=\beta .
\]
The variational argument also gives \(x(0+)=\infty\). Define \(W(q)=\int_0^1\sum_j w_j(t)\min(q,r_j(t))\,dt\). Because \(x\) and \(d_j\) are strictly monotone at positive levels in the support, \(W'(x(y))=L(y)\). The equality \(W(0)=0\) therefore gives \(W=\beta P\), with \(\int_0^1\sum_jw_jr_j\,dt=2\beta\).

Let \(a_y\) be the hitting time \(d_1(a_y)=y\) and \(b_y\) the time \(d_2(b_y)=y\), using \(b_y=1\) if there is no hit. Then \(a_y\le b_y\). For \(q=x(y)\), the truncated occupancy integral is
\[
\int_0^{a_y}w_1r_1\,dt+\int_0^{b_y}w_2r_2\,dt
=2\beta-W(q)+qW'(q)=\beta e^{-q}(2+2q+q^2).
\]
Use \(d_1'=T_1\), \(d_2'=T_2-T_1\) in \eqref{eq:coeffintegral} and integrate first over reward layers. The ordinary layer term uses the preceding truncated integral minus \(\int_0^{a_y}w_2r_2\,dt\). Subtracting the offline correction \(\beta q^3e^{-q}\) from the layer term leaves \(x(y)[2L(y)-w_2(a_y)+w_2(0)]\). Put \(s_0=w_1(0)+w_2(0)\) and \(\rho=w_2(0)\). The rare-reward term is \(D\int_0^1w_1r_1\,dt=D(1-s_0)\). Since \(w_1T_1+w_2T_2=T_2(1)\), the variation identities give
\begin{equation}\label{eq:H14}
2a(x,D)=D(1-s_0)+2[T_2(1)-D\beta]
-\int_0^1 w_2r_2(T_1-D)\,dt .
\end{equation}
Indeed, \(\int_0^c x(y)L(y)\,dy=\int_0^1\sum_j w_j(T_j-D)\,dt\), and \(w_2(a_y)-\rho=\int_0^{a_y}w_2r_2\,dt\).

Write \(\mu=G(0)\). The invariant gives \(T_2(1)=s_0\mu\). Integrating \((w_1+2w_2)'=w_1r_1+w_2r_2\) gives \(s_0+\rho=2(1-\beta)\). Since \(T'_2=-r_2(T_2-T_1)\), the product rule gives \((w_2T_2)'=w_2r_2T_1\). Integrating it and \(w_2'=r_2w_2\) shows
\[
\int_0^1w_2r_2(T_1-D)\,dt=T_2(1)-\rho\mu-D(1-\rho).
\]
Substitution into \eqref{eq:H14} yields
\begin{equation}\label{eq:R2}
2a(x,D)=(s_0+\rho)\mu+D(2-s_0-\rho-2\beta)=2(1-\beta)\mu.
\end{equation}
For all \(t>0\), the positive threshold \(d_2(t)\) and positive ordinary tail on \((0,c)\) imply \(T_2(t)<\mu\), so \(\beta=\int_0^1 T_2(t)\,dt<\mu\). Applying this at the attaining profile of \eqref{eq:K2} proves the strict lower bound in \eqref{eq:maincoef}.

\appendix
\clearpage
\section{Fixed-capacity transfer.}\label{app:transfer}
\subsection{Online comparison at equal mean count.}\label{app:equalmean}
Fix \(F\). Write \(V_j(m)=V_j(m;F)\), set \(V_0(m)=V_j(0)=0\), and let \(d_j(m)=V_j(m)-V_{j-1}(m)\) and \(g(z)=\mathbb E(X-z)^+\). Accepting \(y\) with \(m\) future offers and \(j>0\) choices left yields \(y+V_{j-1}(m)\), and rejection yields \(V_j(m)\). Backward induction thus gives

\[
V_j(m+1)=V_j(m)+g(d_j(m)).
\]

The attaining policy accepts exactly when \(j>0\) and \(y\ge d_j(m)\), with either action allowed at equality. On \(z\ge0\), \(g\) is nonnegative, weakly decreasing and \(1\)-Lipschitz, by the corresponding properties of \((X-z)^+\). Initially all \(d_j\) are zero. If \(d_{j-1}(m)\ge d_j(m)\ge0\), then for \(j\ge2\)

\[
d_j(m+1)=d_j(m)+g(d_j(m))-g(d_{j-1}(m))\in[d_j(m),d_{j-1}(m)].
\]

Also \(d_1(m+1)=d_1(m)+g(d_1(m))\ge d_1(m)\). Inductively \(d_j(m+1)\ge d_j(m)\ge0\) for all \(j\) and \(d_j(m+1)\le d_{j-1}(m+1)\) for \(j\ge2\). Thus the increments \(V_j(m+1)-V_j(m)\) decrease weakly with \(m\). Summing increments forward when \(m\ge n\) and subtracting earlier increments when \(m<n\) gives

\[
V_k(m)\le V_k(n)+(m-n)[V_k(n+1)-V_k(n)].
\]

Every online policy in the rate-\(n\) Poisson process with mark law \(F\) has expected reward at most \(V_k(n)\). Conditional on the arrival count being \(m\), its expected reward is at most \(V_k(m)\), even when given the count and times at the start. For any fixed realization of the times the marks are still iid and the times can be hardcoded into an \(m\)-offer policy. Average the displayed inequality over the count of mean \(n\).
\subsection{Offline comparison for any capacity.}\label{app:pair}
Write \(b_{n,k}(p)=B_{n,k}(np)\). For integers \(n\ge\max(k,2)\), set \(q=1-e^{-p}\) with \(0<p\le1\). Split a Poisson count of mean \(np\) into \(n\) independent counts of mean \(p\). The occupied-cell count has law \(\operatorname{Bin}(n,q)\) and is at most the full count. Differentiating the binomial sum gives \(b'_{n,k}(q)=n\Pr(\operatorname{Bin}(n-1,q)\le k-1)\), decreasing in \(q\) by coupling the trials through common uniforms. Therefore
\[
b_{n,k}(p)-P_k(np)\le n(p-q)\Pr(\operatorname{Bin}(n-1,q)\le k-1).
\]
For \(Y\sim\operatorname{Bin}(n,q)\), counting ordered pairs of successes gives
\[
n(n-1)q^2\Pr(\operatorname{Bin}(n-2,q)\le k-1)
=\mathbb E[Y(Y-1)\mathbf1_{\{Y\le k+1\}}]
\le (k+1)b_{n,k}(q).
\]
The probability in the previous display with \(n-1\) trials is at most the one with \(n-2\) trials. The series \((p-q)/q^2=\sum_{\ell\ge0}q^\ell/(\ell+2)\) increases in \(q\). Its endpoint at \(p=1\) is \(e^{-1}/(1-e^{-1})^2<1\), using \(e>8/3\). Hence \(b_{n,k}(p)\le[1+(k+1)/(n-1)]P_k(np)\). At \(p=0\) both sides vanish.
\subsection{Sharper comparison for two choices.}\label{app:twochoice}
For \(n\ge80\) and \(0\le x\le n\),

\begin{equation}\label{eq:T1}
B_{n,2}(x)\le (1+2/(3n))P_2(x).
\end{equation}

The formulas are \(B_{n,2}(x)=2-(1-p)^{n-1}(2+x-2p)\) and \(P_2(x)=2-e^{-x}(2+x)\). If \(0<p\le1/8\), the series for \(-\log(1-p)\) gives \(-\log(1-p)\le p+p^2/[2(1-p)]\). Thus \(e^y\ge1+y\) gives

\[
(1-p)^{n-1}\ge e^{-x}\left(1+\frac{x}{n}-\frac{x^2}{2n(1-p)}\right).
\]

Multiplying by \(2+x-2p=2(1-p)+x\) and subtracting gives

\[
n(B_{n,2}(x)-P_2(x))\le e^{-x}\left(\frac{x^3}{2(1-p)}+\frac{2x^2}{n}\right).
\]

Write \(E(x)=e^xP_2(x)=2e^x-2-x\). Its series yields \(E(x)\ge x^2\) and \(E(x)\ge(1/3+1/\sqrt3)x^3\ge(9/10)x^3\). The second bound uses \(x^2+x^4/12\ge x^3/\sqrt3\) plus the term \(x^3/3\). Dividing the last display by \(P_2(x)\) gives an upper bound of \(40/63+2/n<2/3\). If \(p>1/8\), then \(x\ge10\) and \(n<8x\). Since \(B_{n,2}\le2\) and \(E(x)\ge x^5/60\), the same ratio is at most \(n(2+x)/E(x)\le 480(2+x)/x^4\le576/1000<2/3\). The point \(x=0\) follows from the formulas.
\subsection{Proof of the transfer and convergence.}\label{app:transferproof}
For any list of nonnegative marks, its top-\(k\) sum is the integral over \(y\in[0,\infty)\) of the number of marks strictly greater than \(y\) truncated at \(k\). The accepted sum is the integral of the number of accepted marks strictly greater than \(y\). Both follow by writing each mark \(v\) as \(\int_0^\infty\mathbf 1_{\{v>y\}}\,dy\). Nonnegativity permits taking expectations inside the integrals.

First let \(F\) have finite support. In a rate-\(n\) Poisson process of \(F\)-marks, ignoring zero marks leaves a marked-Poisson model from the definition of \(\beta_k\). For the Poisson count and independence properties used here and below, conditional on the original Poisson count of mean \(\lambda\), classify the iid arrivals into disjoint time or mark classes with probabilities \(p_i\). Averaging the conditional multinomial generating function gives \(\exp(\lambda\sum_i p_i(z_i-1))\), which factors into independent Poisson generating functions. The conditional marks in each class have the corresponding restricted law. Omitting zero marks preserves the offline sum and permits a policy from the definition to operate on the positive marks.

Put \(x(y)=n\Pr(X>y)\). In the finite and Poisson models the offline integrals respectively use \(B_{n,k}(x(y))\) and \(P_k(x(y))\). Appendix~\ref{app:equalmean} and the definition of \(\beta_k\) give \(V_k(n;F)\ge\beta_k\int_0^\infty P_k(x(y))\,dy\). Appendix~\ref{app:pair} proves the desired lower bound. For general \(F\), use \(X_b=2^{-b}\lfloor2^b\min(X,b)\rfloor\) for integer \(b\ge1\). These finite-support marks increase to \(X\) and have positive mean eventually. Executing their policy on rounded offers gives at least its rounded reward on the original offers. The rounded offline sums converge by monotone convergence, giving the bound for general \(F\).

For the opposite limit inequality, fix \((\lambda,G)\) from the definition and \(M=\max\operatorname{supp}(G)\). For integer \(n\ge\max(k,\lceil\lambda\rceil)\) use a law that equals an independent \(G\)-mark with probability \(\lambda/n\), and zero otherwise. In the Poisson process retain only the first arrival in each of \(n\) equal cells. The probability of some cell having two or more arrivals is at most \(\lambda^2/(2n)\), by bounding its indicator by the number of unordered pairs in that cell and summing the Poisson factorial moments.

The retained process has the online value of the \(n\)-offer law with independent \(G\)-marks of probability \(q'=1-e^{-\lambda/n}\) and zero otherwise. Such a finite policy runs at the first arrival of each nonempty cell and skips empty cells at their end. Conversely the finite policy can simulate the conditional first-arrival time on seeing a positive mark, or an empty cell on seeing a zero. The conditional times are independent of the marks and independent across cells. It can therefore run the retained-process policy. The rest of an occupied cell carries no retained arrival, so it discloses no further information about future marks or cells. The unrestricted Poisson optimum is at least the retained-process value by ignoring later arrivals in occupied cells. It is at most that value plus \(kM\lambda^2/(2n)\): execute any unrestricted-process policy on the retained input with the same randomization. Both rewards coincide if every cell contains at most one arrival, and both lie in \([0,kM]\). The offline values differ by at most the same bound by the same input coupling.

Finally couple the two finite laws with probabilities \(\lambda/n\) and \(q'\) by common uniforms per cell and common \(G\)-marks. Their input lists differ with probability at most \(n(\lambda/n-q')\le\lambda^2/(2n)\). Each online policy evaluated in both models with common internal coins has expectations differing by at most \(kM\lambda^2/(2n)\). Taking suprema over the same class of rules bounds the difference in online optima by the same amount. The same bound holds for the offline expectations. The original Poisson denominator is positive. Thus the finite-law ratios converge to that of the fixed Poisson model. Infimizing the resulting upper bounds on \(\limsup_n\gamma(k,n)\) over \((\lambda,G)\) gives \(\limsup_n\gamma(k,n)\le\beta_k\). Appendix~\ref{app:pair} gives \(\liminf_n\gamma(k,n)\ge\beta_k\). For \(k=2,n\ge80\), using \eqref{eq:T1} in the lower transfer also gives \(\gamma(2,n)\ge\beta_2/(1+2/(3n))\).

\section{Generalized Poisson profiles and compactness.}\label{app:profiles}
\subsection{The Poisson equation and approximation.}\label{app:ode}
For a finite-rate stream of intensity \(\lambda\) and mark \(X\), condition on the first arrival and its mark. With \(d_j=U_j-U_{j-1}\), this gives
\[
U_j(t)=\int_0^t \lambda e^{-\lambda(t-s)}
  \left[U_j(s)+\mathbb E(X-d_j(s))^+\right]\,ds .
\]
The equation follows first for a fixed maximum number of arrivals, using the continuation values with one fewer arrival allowed. Passage to the unrestricted equation is uniform on \([0,1]\), since the expected value of the ignored arrivals is bounded by \(\mathbb E X\,\mathbb E(\operatorname{Pois}(\lambda)-m)^+\) after \(m\) arrivals. Differentiation gives \(U_j'(t)=\lambda\mathbb E(X-d_j(t))^+\). The field is Lipschitz in the value vector. The difference \(d_1-d_2\) satisfies \((d_1-d_2)'=d_1'-a(t)(d_1-d_2)\) with \(a(t)\) a nonnegative secant rate. Since \(d_1'\ge0\), the integrating-factor formula gives \(d_1\ge d_2\) and hence \(d_2'\ge0\). Discretizing a bounded mark with a coupling of sup norm error at most \(\epsilon\) changes both optima by at most \(j\epsilon\) with budget \(j\). An online policy on the discretized input can simulate the old input by drawing each original mark conditionally on its discretized value.

A generalized profile is a pair \((x,D)\) with \(D\ge0\) and \(x:(0,\infty)\to[0,\infty\)) right-continuous, nonincreasing, finite at every positive argument, and zero on \([M,\infty\)) for some finite \(M>0\). Define
\[
\mathcal H(x,D)=D+\int_0^\infty P_2(x(y))\,dy .
\]
For \(a>0\), the shifted tail \(y\mapsto x(a+y)\) for \(y\ge0\) specifies a finite-rate Poisson mark process. For example, if \(x(a)>0\), draw \(s\) uniformly on \((0,x(a))\) and use mark \(\sup(\{y>0:s<x(a+y)\}\cup\{0\})\) at rate \(x(a)\). Its rate above \(y\) is \(x(a+y)\) by right continuity and monotonicity. If \(x(a)=0\), use zero rate. Let \(u_j^a(t)\) be the solution on \([0,1]\) with \(u_0^a=0,u_j^a(0)=0\) and
\begin{equation}\label{eq:H2}
(u_j^a)'(t)=D+\int_{a+u_j^a(t)-u_{j-1}^a(t)}^\infty x(y)\,dy,\qquad j=1,2.
\end{equation}
This is the limit of the online values for the shifted tail plus an independent rare mark \(L\) at rate \(D/L\). To justify the limit and existence, extend the stop-loss function for the bounded shifted marks to negative \(z\) by \(\int_a^\infty x(y)\,dy-zx(a)\), and use the same extension with its total intensity for the approximating processes. All those fields have a common Lipschitz constant on the value vector for \(L\ge1\). Their online solutions have nonnegative thresholds, and their derivatives are bounded above by \(D+M x(a)\), the expected total available reward per unit time. On this bounded value range the stop-loss functions converge uniformly. The difference of two solutions then obeys the integral inequality \(\|u(t)-v(t)\|_\infty\le\delta t+K\int_0^t\|u(s)-v(s)\|_\infty\,ds\) when the field discrepancy is at most \(\delta\) and the common Lipschitz bound is \(K\). Iteration bounds the difference by \(\delta e^K\). Thus the approximating solutions converge uniformly. The integral equation gives \eqref{eq:H2} for the limit, and the same estimate gives uniqueness. It also gives \(0\le u_2^a-u_1^a\le u_1^a\), since these inequalities hold for the approximating Poisson solutions by the Poisson equation above.

On a common arrival sample, shifting all marks down by \(b-a\ge0\) and flooring at zero changes each offline sum by at most \(2(b-a)\) and each \(j\)-choice online value by at most \(j(b-a)\). For the online bound, compute the new marks on the old input to simulate any shifted-input policy. In the other direction, sample the old marks conditional on the new marks, independently across arrivals, to simulate an old-input policy and transfer its chosen indices. Conditional on a new positive mark the old one is determined. Conditional on a new zero it has its known law restricted to the marks floored at zero. Zero arrivals can be omitted because they form an independent stream that can be simulated without actual arrivals or reward. This follows from independent Poisson splitting. A policy can count a selection from that stream against its virtual budget without making an actual selection. The bound also holds for finite offers by the same conditional sampling without Poisson splitting. Applying the shift to the approximating processes in \eqref{eq:H2} shifts the rare mark from \(L\) to \(L-(b-a)\), which has the same limiting contribution \(D\). Therefore \(0\le u_j^a(t)-u_j^b(t)\le j(b-a)\) for every \(0<a\le b\) and \(t\in[0,1]\).

Define \(u_j(t)=\lim_{a\downarrow0}u_j^a(t)\) and \(\mathcal U_j(x,D)=u_j(1)\). The convergence is uniform with error at most \(ja\), so \(u_j\) is continuous, starts at zero, and has the threshold inequalities above. The offline value of the shifted profile is \(D+\int_a^\infty P_2(x(y))\,dy\), within \(2a\) of \(\mathcal H\). The finite-rate experiments used to approximate the shifts have bounded marks for each \(L\) and can be rounded to finite positive mark laws by the preceding rounding argument. Thus \(\mathcal U_2(x,D)\ge\beta_2\mathcal H(x,D)\) for every generalized profile, including the all-zero profile. The constant \(D\) contributes to the stop-loss function at every finite threshold and to the offline benchmark. The tail function \(x\) by itself does not determine this contribution.

Here is the precise convergence used below. Suppose \(n\to\infty\), \(D_n\to D\), and \(x_n(y)=n\Pr(Y_n>y)\) with each \(Y_n\) in \([0,M]\). Suppose \(x_n\to x\) at almost every \(y>0\), and \(\sup_n x_n(a)<\infty\) for every \(a>0\). Use \eqref{eq:H1} with this \(x_n,D_n\). Then
\begin{equation}\label{eq:H3}
\widehat H_n\longrightarrow\mathcal H(x,D),\qquad
\widehat V_j(n)\longrightarrow\mathcal U_j(x,D)\quad(j=1,2).
\end{equation}
For the offline assertion, \(B_{n,2}(x_n(y))\to P_2(x(y))\) at every point of convergence, by the explicit binomial kernel in Appendix~\ref{app:twochoice}. Dominate by \(2\) on \([0,M]\). For the online assertion, shift the ordinary marks down by \(a>0\) and floor them at zero. The difference in the online values before and after the shift is at most \(ja\), by using the actual finite laws approximating both generalized profiles as in Section~\ref{sec:profiles}. At fixed \(a\), the stop-loss fields of the shifted profiles converge uniformly on nonnegative arguments by the bound \(|D_n-D|+\int_a^M |x_n-x|\) and bounded convergence. Their Lipschitz constants are bounded by a common finite \(K\) on nonnegative threshold arguments, since \(x_n(a)\) and \(x(a)\) are bounded. Formula \eqref{eq:H1} for the shifted profile is a time step \(1/n\) approximation to \eqref{eq:H2}. To verify convergence, let \(\delta_n\to0\) bound the sup discrepancy of the two fields on vectors with nonnegative thresholds. The exact solution varies at most at speed \(D+Mx(a)\), so after one step the error at the grid point is at most \((1+2K/n)\) times the preceding error plus \(\delta_n/n+K(D+Mx(a))/n^2\). Sum from error zero for \(n\) steps, using \((1+2K/n)^n\le e^{2K}\), to obtain a vanishing error. Finally let \(a\downarrow0\), since the errors from both shifts are at most \(ja\).
\subsection{Compactness along sharp sequences.}\label{app:compact}
First consider an ordinary \(n\)-offer law with offline value \(H\). For \(a>0\), put \(p=\Pr(X>a)\), \(F^a=\operatorname{law}((X-a)^+)\), and choose an integer \(m\) with \(1\le m\le n-2\). Use an optimal policy for \(F^a\) on the first \(n-m\) offers, skipping zero shifted values. Accept the remaining required number of original marks \(>a\) in the last \(m\) offers, up to the budget. If at least two of these offers exceed \(a\), the entire policy earns at least its shifted first-stage reward plus \(2a\). On the other event it earns at least the shifted reward. Also \(H_2(n;F^a)\ge H-2a\), by the pathwise shift bound. A uniformly random subset of \(n-m\) of the \(n\) shifted offers contains each one of the two largest offers with inclusion probability \(1-m/n\), using a fixed ordering of indices for ties. The top-two sum on the subset is at least the sum of the retained members of that pair. Since the subset has the iid law of the first \(n-m\) offers,
\begin{equation}\label{eq:H4}
V_2(n;F)\ge\gamma(2,n-m)(1-m/n)(H-2a)
+2a\Pr(\operatorname{Bin}(m,p)\ge2).
\end{equation}
The zero-mean shifted case also satisfies this inequality: then \(H-2a\le0\) and the shifted reward is zero.

Suppose \(n\to\infty\), and original laws have ratios tending to \(\beta_2\). Apply the reduction of Section~\ref{sec:profiles} and rescale \(c,Y,D\) by \(1/\widehat H_n\), so that the reduced profiles have \(\widehat H_n=1\). Their online values lie between \(\gamma(2,n)\) and the original ratios, hence tend to \(\beta_2\). Both the normalized caps \(c_n\) and the normalized \(D_n\) are at most one, since each is at most \(\widehat V_1(n)\le\widehat V_2(n)\le\widehat H_n\). For every fixed \(a>0\), the normalized \(x_n(a)\) are bounded. Otherwise take a subsequence with \(x_n(a)\to\infty\) and approximate each generalized profile by an ordinary law with offline and online errors at most \(1/n\), using Section~\ref{sec:profiles} with \(L>a\). The ordinary law has \(p\ge x_n(a)/n\), since replacement by \(L\) can only increase the chance to exceed \(a\). In \eqref{eq:H4} choose \(m=\lceil n/\sqrt{x_n(a)}\rceil\). Eventually \(m\le n-2\), \(m/n\to0\), and \(mp\to\infty\). The probability in \eqref{eq:H4} tends to one: the count has variance at most \(mp\), so its probability of being at most one is at most \(mp/(mp-1)^2\) for \(mp>1\). By Theorem~\ref{thm:transfer} the right side then tends to \(\beta_2(1-2a)+2a>\beta_2\), a contradiction.

By the pointwise bounds, extract a subsequence on which \(D_n,c_n\) and all the \(x_n(q)\) for positive rational \(q\) converge. Extract these subsequences successively from bounded real sequences, then take a diagonal subsequence. The rational point limits are nonincreasing. Set \(x(y)=\sup_{q>y,\,q\in\mathbb Q}\lim_n x_n(q)\). This is finite at every \(y>0\), nonincreasing and right-continuous. Rational points on either side of \(y\) squeeze \(x_n(y)\) to \(x(y)\) at every continuity point of \(x\). The exceptional set is countable because on each \([1/h,h]\), \(h=2,3,\ldots\), there can be only finitely many jumps of size greater than \(1/b\) for each integer \(b\ge1\). Thus \eqref{eq:H3} applies. It gives \(\mathcal H=1\), \(\mathcal U_2=\beta_2\), and \(c=\mathcal U_1\) via \(c_n=\widehat V_1(n)-D_n/n\). For every \(y>c\), \(x_n(y)=0\) eventually, hence \(x(y)=0\) for \(y\ge c\) by right continuity. Since \(\mathcal U_2\le2\mathcal U_1\), \(c\ge\beta_2/2>0\). Such sharp sequences exist by Theorem~\ref{thm:transfer} and the definition of the infimum. The result applies in particular to any sequence of violations at horizons tending to infinity, since Theorem~\ref{thm:transfer} bounds their ratios from below by a sequence tending to \(\beta_2\).

Finally \(D>0\) for each such limit. If \(D=0\), put \(b=c/2\). For all \(a>0\) the shifted field in the one-choice equation is bounded above by \(x(b)(c-z)\) for \(b\le z\le c\), since \(x\) vanishes above \(c\). If \(u_1^a(t)\) reaches \(b\), integrate the inequality for \(c-u_1^a(t)\) from the first hitting time up to duration one, or up to a proposed first hit of \(c\). It stays at least \((c-b)e^{-x(b)}\) through duration one and so cannot reach \(c\). If the trajectory stays below \(b\), the same bound on \(c-u_1^a(1)\) holds. The uniform limit would give \(u_1(1)<c\), contradicting \(c=\mathcal U_1\). In addition \(D<1\), since \(\mathcal U_2\ge D\) by \eqref{eq:H2}, and \(\beta_2<1\). Thus near-sharp sequences have compact limits after the upper-tail reduction, with a finite rate above every positive level and a strictly positive contribution from rare large rewards.
\subsection{Positive thresholds and logarithmic tails.}\label{app:log}
Fix any subsequential limit \((x,D)\) from Appendix~\ref{app:compact}. First \(x(a)\le160/a\) for \(0<a\le1\). At a continuity point \(a\), repeat the approximation in Appendix~\ref{app:compact} with \(m=\lfloor an/10\rfloor\). If \(x(a)>160/a\), eventually \(mp>16\), so the probability in \eqref{eq:H4} is at least \(1-16/225\) by the same variance bound. Taking limits in \eqref{eq:H4} would require
\[
1-\frac{16}{225}\le\beta_2+\frac{\beta_2(1-2a)}{20}
\le\beta_2+\frac1{20},
\]
which contradicts the certified bound \(\beta_2<0.837172\). Right continuity extends the bound to every \(a\in(0,1)\), and \(x(1)=0\).

Define \(d_1=u_1\), \(d_2=u_2-u_1\), and \(G(z)=D+\int_z^\infty x(y)\,dy\) for \(z>0\). The profile has \(x\not\equiv0\), since otherwise \(\mathcal H=\mathcal U_2=D\). Choose \(v_0>0\) with \(r=x(v_0)>0\), and put \(\ell=\min(D,v_0/2)>0\). In \eqref{eq:H2} for \(a\le v_0/4\), we have \(d_1^a(t)\ge Dt\) and \(d_2^a(t)\le d_1^a(t)\), where \(d_j^a=u_j^a-u_{j-1}^a\). Then
\[
(d_2^a)'(t)=\int_{a+d_2^a(t)}^{a+d_1^a(t)} x(y)\,dy
\ \ge\ r(\ell t-d_2^a(t)).
\]
For \(d_2^a(t)\le\ell t\) this follows by integrating through \(a+\ell t\le v_0\). For the other case the left side is nonnegative. Integrating with factor \(e^{rt}\) gives \(d_2^a(t)\ge r\ell e^{-r}t^2/2\). Taking the limit, both \(d_j(t)\) are at least \(b_0t^2\) for \(t\in[0,1]\), where \(b_0=\min(1,D,r\ell e^{-r}/2)>0\). Thus on any closed subinterval of \((0,1]\) the fields in \eqref{eq:H2} converge uniformly along the trajectories. The limit satisfies \(u_j'=G(d_j)\) there. We have \(d_1'>0\), and \(d_1-d_2>0\) at each \(t>0\). For the latter claim, the difference solves \(w'=G(d_1)-q w\) with \(q\) the secant slope of \(-G\) between \(d_1,d_2\), or zero at equality. Integrate over \([t/2,t]\), where \(q\) is bounded, \(G(d_1)\ge D>0\), and \(w(t/2)\ge0\). If \(s=\sup\{y:x(y)>0\}\), then \(d_2(t)<s\). Otherwise integrate \(d_2'\le x(s/2)(s-d_2)\) between a first hit of \(s/2\) and a first hit of \(s\) to get a contradiction. Since \(x\) is positive on \((0,s)\), the formula \(d_2'=\int_{d_2}^{d_1}x\) now gives \(d_2'>0\) for \(t>0\).

The bound \(x(y)\le160/y\), the support cutoff at one, and the lower bounds on \(d_j(t)\) give a finite constant \(A\ge1\) with
\[
T_j(t):=G(d_j(t))\le A(1+\log(1/t)),\qquad
d_1(t)\le 2A\,t(1+\log(1/t))\qquad(0<t\le1).
\]
The second inequality follows by integrating the first for \(j=1\) from a positive time and using \(d_1(0)=0\). For each \(t>0\) set \(r_j(t)=x(d_j(t))\). On every interval \([\epsilon,1]\), \(\epsilon>0\), solve backwards for \(w_2'=r_2w_2\), \(w_1'=r_1w_1-r_2w_2\), with \(w_1(1)=0,w_2(1)=1\). These weights agree on overlaps by the integrating-factor formulas, are nonnegative, and have sum at most one, since the derivative of their sum is \(r_1w_1\ge0\). On \([\epsilon,1]\) the functions \(T_j\) are absolutely continuous. Since each \(d_j\) is strictly increasing, the countably many discontinuities of \(x\) affect at most countably many times. Consequently \(T_1'=-r_1T_1\) and \(T_2'=-r_2(T_2-T_1)\) almost everywhere. Differentiating gives \(w_1T_1+w_2T_2=T_2(1)\ge D\), so
\begin{equation}\label{eq:H5}
w_1(t)+w_2(t)\ge \frac{D}{A(1+\log(1/t))}.
\end{equation}

Let \(v>0\) be in the support of the ordinary mark rate, meaning every neighborhood of \(v\) has positive rate. For sufficiently small \(\epsilon>0\), take \(\mu\) to be the ordinary rate restricted to \([v-\epsilon,v+\epsilon]\) and divided by its positive mass there. This restriction is well-defined by the finite-rate construction in Appendix~\ref{app:ode} starting at any \(a<v-\epsilon\) and shifting the marks back by \(a\). Delete a rate of \(\eta\mu\) for small \(\eta>0\), leaving the drift \(D\) unchanged. Use \(u^\eta\) for the reduced solution and \(\mathcal H^\eta\) for the reduced offline value. By simulating the deleted independent Poisson stream on the reduced input, one can transfer the choices of any full-input policy with expected loss at most the expected sum of the deleted marks, \(\eta(v+\epsilon)\). Conversely the full-input policy can thin the deleted stream and run any reduced-input policy. These comparisons apply to the finite-rate shifted profiles with a common rare mark, and hence in their uniform limits. Thus \(0\le u_j(t)-u_j^\eta(t)\le\eta(v+\epsilon)\) throughout \([0,1]\).

For \(t\in[\delta,1]\), \(\delta>0\), let \(r_j^\eta(t)\) be the secant slope of the negative reduced field between \(d_j(t)\) and \(d_j^\eta(t)\), using the reduced tail at the point of equality. The thresholds are bounded away from zero for small \(\eta\). The reduced trajectory satisfies its unshifted equation there by the same limit of \eqref{eq:H2} on positive thresholds. Therefore \(\Delta=u-u^\eta\) satisfies
\[
\Delta_j'=-r_j^\eta(\Delta_j-\Delta_{j-1})+\eta\int (z-d_j)^+\,\mu(dz).
\]
The secants converge almost everywhere to \(r_j(t)\) and are uniformly bounded on \([\delta,1]\). In fact \(d_j^\eta\) converges uniformly to \(d_j\), and the reduced tail differs from \(x\) by at most \(\eta\). Remove the countably many times at which \(d_j\) hits a discontinuity of \(x\), and use continuity of \(x\) at the remaining times. The backwards weights defined with \(r^\eta\) then converge uniformly to \(w\) on \([\delta,1]\) by bounded convergence in the integrating-factor formulas. Multiplying the last differential equation by these weights and integrating gives
\[
\frac{\Delta_2(1)}{\eta}\ge
\sum_{j=1}^2\int_\delta^1 w_j^\eta(t)\int (z-d_j(t))^+\,\mu(dz)\,dt .
\]
The discarded boundary term is nonnegative. On the other hand \(\Delta_2(1)\le\beta_2(\mathcal H-\mathcal H^\eta)\) by \(\mathcal U_2=\beta_2\mathcal H\) and Appendix~\ref{app:ode} applied to the reduced profile. By the mean-value theorem and \(0\le P_2'\le1\),
\[
\lim_{\eta\downarrow0}\frac{\mathcal H-\mathcal H^\eta}{\eta}
=\int_0^\infty P_2'(x(y))\,\mu((y,\infty))\,dy .
\]
Pass first to \(\eta\downarrow0\) and then \(\delta\downarrow0\), using the weight sum bound. Finally let \(\epsilon\downarrow0\), using the \(1\)-Lipschitz property of \((z-d_j)^+\) in \(z\) and dominated convergence in the offline integral. This proves
\begin{equation}\label{eq:H6}
\sum_{j=1}^2\int_0^1 w_j(t)(v-d_j(t))^+\,dt
\le\beta_2\int_0^v P_2'(x(y))\,dy
\le\beta_2 v(1+x(v-))e^{-x(v-)} .
\end{equation}
In the last inequality, \(x(v-)\) is the left limit of the tail, finite for \(v>0\), and \(P_2'\) is nonincreasing.

For sufficiently small \(v>0\) and all \(t\in[v^2,2v^2]\), the bound on \(d_1(t)\) gives \(d_j(t)\le v/2\). By \eqref{eq:H5} the left side of \eqref{eq:H6} is at least \(D v^3/[2A(1+2\log(1/v))]\). The inequality \((1+z)e^{-z}\le2e^{-z/2}\) for \(z\ge0\) follows by maximizing \((1+z)e^{-z/2}\). Using it in \eqref{eq:H6} gives
\[
x(v-)\le2\log\!\left(\frac{4A\beta_2(1+2\log(1/v))}{Dv^2}\right)
\]
at sufficiently small support points \(v\). To bound \(x(y)\) with \(x(y)>0\), take the first support point \(v\ge y\). The support at positive levels is relatively closed and there is a support point above \(y\) because \(x(y)>0\). When \(v>y\), \(x(v-)=x(y)\) by absence of rate on \((y,v)\). When \(v=y\), \(x(v-)\ge x(y)\). For other \(v\) bounded away from zero the earlier \(160/a\) bound suffices. In particular, for a finite constant \(K\) depending on the profile,
\begin{equation}\label{eq:H7}
x(y)\le K(1+\log(1/y))\qquad(0<y\le1).
\end{equation}
\subsection{Variations and full support.}\label{app:variations}
For \(v>0\), denote the first expression in \eqref{eq:H6} by \(A(v)\). In the deletion argument of Appendix~\ref{app:log} on \([\delta,1]\), the boundary term divided by \(\eta\) is at most \(\delta(v+\epsilon)\), by the expected sum of deleted marks on \([0,\delta]\). Consequently the same argument with this upper bound proves that the derivative of the online value in the deletion direction \(\mu\) is exactly \(\int A(v)\,\mu(dv)\), expressed as online loss per unit of deleted rate. The proof with an added rate \(\eta\) at a single positive \(v\) gives the derivative \(A(v)\) as online gain. The online value minus \(\beta_2\) times offline is nonnegative after this addition and zero at the original profile. Thus \(A(v)\ge\beta_2\int_0^v P_2'(x(y))\,dy\) for every \(v>0\). Combined with \eqref{eq:H6} this gives equality at every support point.
Write
\[
L(v)=\sum_{j=1}^2\int_0^1 w_j(t)\mathbf1_{\{d_j(t)<v\}}\,dt .
\]
Since \(d_j\) is strictly increasing, the sets of times with \(d_j(t)=v\) have measure zero. Consequently \(L\) is continuous and \(A'=L\) for \(v>0\), by dominated convergence. The function
\[
v\longmapsto A(v)-\beta_2\int_0^v P_2'(x(y))\,dy
\]
is nonnegative and vanishes on the mark support by the preceding variation identities. At an atom \(v>0\) of the ordinary mark rate, its left derivative would be \(L(v)-\beta_2P_2'(x(v-))\) and its right derivative \(L(v)-\beta_2P_2'(x(v))\). The right derivative is strictly smaller than the left because \(x(v)<x(v-)\) and \(P_2'\) is strictly decreasing. A local minimum requires the left derivative to be nonpositive and the right derivative nonnegative. Thus there are no atoms, \(x\) is continuous at every positive argument, and \(L(v)=\beta_2P_2'(x(v))\) on the mark support.

For later use, varying \(D\) while holding \(x\) fixed gives
\begin{equation}\label{eq:H13}
\int_0^1(w_1(t)+w_2(t))\,dt=\beta_2.
\end{equation}
Indeed varying \(D\) by \(\eta\) varies the field by the constant \(\eta\), and changes each online value at duration \(t\) in absolute value by at most \(|\eta|t\). The bound follows by adding or deleting an independent stream of rate \(|\eta|/L\) and mark \(L\) before passing to the generalized limit. Apply the same difference equation and weight calculation from Appendix~\ref{app:log} on \([\delta,1]\) with forcing \(\eta\) in each coordinate. The absolute boundary term divided by \(|\eta|\) is at most \(\delta\), so the derivative at \(D\) is the integral on the left. The offline derivative is one. Since \(D>0\), both directions of the variation are permitted and optimality gives \eqref{eq:H13}.

We have \(w_1(t)>0\) for \(t<1\), \(t>0\), by its integrating-factor formula and \(r_2(t)>0\), the latter following from \(d_2(t)<s\). Since \(d_1\) strictly increases from \(0\) to \(c\), \(L(v)\) is strictly increasing on \((0,c)\). If there were a gap \((a,b)\) in the ordinary support with \(0<a<b\le s\) and endpoints in the support, \(x\) would be constant on it. The nonnegative function in the preceding paragraph would be strictly convex on \((a,b)\), since its derivative there equals the strictly increasing \(L\) minus a constant. It vanishes at both endpoints, a contradiction. If the support were bounded away from zero, \(x\) would be a finite constant near zero. But \(A(v)/v\le L(v)\to0\) as \(v\downarrow0\), by positivity of both thresholds at every positive time. This contradicts \(A(v)\ge\beta_2\int_0^v P_2'(x(y))\,dy\) with a finite constant tail near zero. Thus the support contains \((0,s]\). At \(s\) the identity \(L(s)=\beta_2P_2'(x(s))=\beta_2\) holds. If \(s<c\), the strict increase up to \(c\) would give \(L(s)<L(c)=\beta_2\) by \eqref{eq:H13}. Hence \(s=c\). It follows that \(x\) is strictly decreasing on \((0,c)\), vanishes from \(c\) on, and tends to infinity as \(v\downarrow0\) because \(L(v)=\beta_2P_2'(x(v))\to0\).
\section{Integer coverage and the uniform floor.}\label{app:floor}
Let \(G_{\mathrm m}\) denote the mesh denominator and \(S=10^{15}\) the integer scale. If \(r_{i,j}\) is a scaled cutoff and \(f_j\) the scaled lower occupation mass, start with \(f_1=0,f_2=S\). For each offer record \((r_{i,1},f_1),(r_{i,2},f_2)\), then update simultaneously by
\[
\begin{aligned}
f_1^+&=\left\lfloor\frac{f_1(nS-r_{i,1})+f_2r_{i,2}}{nS}\right\rfloor,\\
f_2^+&=\left\lfloor\frac{f_2(nS-r_{i,2})}{nS}\right\rfloor .
\end{aligned}
\]
At \(z=i/G_{\mathrm m}\) the sum \(\sum_{(r,f)} f\min(r,Si/G_{\mathrm m})/(nS^2)\) is a lower bound on \(W(z)\). The checker additionally rounds this quotient down on scale \(S\). It upper bounds \(B(z)\) by subtracting a lower bound on the deficit from two. The factor \((1-z/n)^{n-1}\) is computed by repeated squaring with downward rounding on scale \(10^{18}\), and the other positive factor and the final deficit are rounded down on scale \(S\). The endpoint test in Section~\ref{sec:certificates} is applied with these bounds. In particular, the 48-knot policy gives \(0.837\) at every horizon \(2801,\ldots,7971\). The stronger rows of Table~\ref{tab:ranges} cover the smaller horizons.

For the Poisson calculation, use a rate-12 opportunity process on \([0,1]\) with independent coordinates uniform on \((0,12)\). For a tail \(x\), a point of coordinate \(q\) receives the reward given by the inverse tail at \(q\), with reward zero whenever the coordinate exceeds the total ordinary intensity. The policy uses 480 equal time blocks. It interpolates the same 48-knot table at the block midpoints and uses cutoffs 12 in the last block. Let \(T_{15}\) be the degree-15 Taylor polynomial of the exponential and put \(a=1/40\), the mean count per block. The weight \(p_m=T_{15}(-a)a^m/m!\) for \(0\le m\le12\) is a lower bound on the count probability, and \(q_m=\sum_{\ell=m+1}^{12}p_\ell\) bounds the probability of more than \(m\) opportunities. For each block, advance the conditional inventory probabilities \(f^{(m)}\) for the first \(m\) opportunities by the two-slot transition above with denominator \(12S\), using rational arithmetic. Sum \(p_m f^{(m)}\) for the end occupations and \(q_m f^{(m)}\) for the expected visits before opportunities. The latter counts opportunity \(m+1\) precisely when it exists. Rounding the two accumulated vectors down gives lower bounds, and the first vector initializes the next block. The recorded cutoff and visit pairs give the corresponding lower coverage by the same sum with denominator \(12S^2\). A downward-rounded \(S T_{15}(-1/G_{\mathrm m})\) iterated by downward multiplication gives a lower bound on the scaled \(e^{-i/G_{\mathrm m}}\). This gives an upper bound on \(P\) at each endpoint. Since \(-P''(z)=ze^{-z}\le\min(1,z)\), the chord and endpoint arguments apply with \(G_{\mathrm m}=200\). The result is \(W(z)\ge0.83707P(z)\) for all \(z\ge0\).

The last inequality gives the same guarantee for arbitrary finite-support positive Poisson mark laws. To see the extension beyond coordinate 12, retain coordinates up to 12 from an intensity-one process in tail coordinates. Apply the policy to this restriction and ignore later coordinates. Its coverage is constant beyond 12 and the certified tail bound in the checker uses the full benchmark bound two. If the rate is less than 12, the additional opportunities can be simulated as independent zero rewards. Hence \(\beta\ge0.83707\). For \(n\ge7972\) use Theorem~\ref{thm:transfer} and the integer comparison \(3\cdot7972(83707-83700)\ge2\cdot83700\). This gives
\[
\gamma(2,n)\ge \frac{0.83707}{1+2/(3n)}\ge0.837 .
\]
\clearpage
\section{Finite rate estimates.}\label{app:rates}
\subsection{The initial field and largest rate.}\label{app:rateinitial}
Take a normalized finite minimizer as in Section~\ref{sec:tangent}. Here \(m=n-1-i\) and \(\alpha=x_0/n\). Assume \(n\ge5000\) and \(\gamma\le21/25\). Write \(h=1/n\). For \(0\le m<n\) let \(s_{m,j}\) be the secant slope of \(-G\) over \([d_j(m),d_j(m+1)]\), or \(x(d_j(m))\) at equality. The thresholds are nondecreasing and these slopes lie in \([0,x(d_j(m))]\subseteq[0,x_0]\). The recursion \eqref{eq:H1} gives \(d_j(m+1)-d_j(m)=h(T_{m,j}-T_{m,j-1})\). Thus
\begin{equation}\label{eq:Q4}
\binom{T_{m+1,1}}{T_{m+1,2}}
=
\begin{pmatrix}1-hs_{m,1}&0\\ hs_{m,2}&1-hs_{m,2}\end{pmatrix}
\binom{T_{m,1}}{T_{m,2}}.
\end{equation}
Both coordinates of \(T_0\) equal \(\mu\). By keeping only the diagonal terms for the first two steps, \(T_{2,j}\ge\mu(1-\alpha)^2\) for \(j=1,2\).

At any reachable state, \(q_{i,j}\ge x(d_j(m))\). If the cutoff were smaller, right continuity would give a level \(y>d_j(m)\) with \(x(y)>q_{i,j}\). The policy would reject a positive fraction of marks above \(y\) and the resulting expected regret would stay positive in the approximations, as in Section~\ref{sec:tangent}. Now couple the universal policy with the policy that uses cutoffs \(s_{n-i-1,j}\) at offer \(i\), using the same uniform quantile for both. At equal positive inventories the second policy selects only if the universal one does, since \(s_{m,j}\le q_{i,j}\) at the reached state. If their inventories differ by at least one, either can decrease by at most one in a step, so their order persists. The second policy therefore has at least as many slots left as the universal policy at every step, almost surely.

Every selection by the universal policy above \(x_0\) occurs in the final two offers by Section~\ref{sec:tangent}. Their expected number is \(2-W(x_0)\ge2(1-\gamma)\). Hence just before the penultimate offer its expected remaining inventory is at least \(2(1-\gamma)\) and its probability of positive inventory is at least \(1-\gamma\). This also holds for the second policy. Its row vector of occupation probabilities at that point is \((0,1)\) times the product of the matrices in \eqref{eq:Q4} with indices \(n-1,n-2,\ldots,2\) in that order. The scalar \(T_{n,2}\) is this row vector multiplied by \(T_2\). Consequently
\begin{equation}\label{eq:Q5}
\gamma=h\sum_{m=0}^{n-1}T_{m,2}
\ge T_{n,2}\ge(1-\gamma)\mu(1-\alpha)^2 .
\end{equation}
The first inequality uses the decrease of \(T_{m,2}\) as \(d_2(m)\) increases.

The elementary bound \((1+u)e^{-u}\le5e^{-9u/10}\) from Appendix~\ref{app:elementary} and \(1-\alpha\le e^{-\alpha}\) in \eqref{eq:Q1} give
\begin{equation}\label{eq:Q6}
(n-1)\alpha\le \frac{10}{9}\log\bigl(105(n-2)/8\bigr).
\end{equation}
This is less than \((n-1)/100\) for \(n\ge5000\). Indeed, \(9(n-1)/1000-\log(105(n-2)/8)\) is increasing there by differentiation, and at \(n=5000\) the first term exceeds \(12\) while \(e^{12}>140000>(105/8)(4998)\). Thus \eqref{eq:Q5} gives \(\mu\le (21/4)(100/99)^2<6\).
\subsection{The rate at a positive reward level.}\label{app:ratepositive}
Fix \(y>0\) with \(x(y)>0\), so \(x(y)<n\) and \(x(y)\) is an interior contact. At each reachable state with \(d_j(m)<y\), we have \(q_{i,j}>x(y)\). A strict inequality in the opposite direction would cause positive regret by rejecting marks above \(y\), and equality would give a kink of \(W\) at the interior contact. For \(m\ge1\) with \(m<ny/\mu\), both thresholds are less than \(y\), by \(d_2(m)\le d_1(m)\le m\mu/n\). Also \(y<\widehat V_1(n-2)\le(n-2)\mu/n\) by the support bound of Section~\ref{sec:finite}. There are at least \(ny/\mu-1\) such positive integer indices \(m\). At each, the universal policy has positive inventory with probability at least \(1-\gamma\), because these offers are at or before the penultimate one. Using the derivative of \(W\) on these indices gives
\begin{equation}\label{eq:Q7}
\gamma B_{n,2}'(x(y))=W'(x(y))
\ge (1-\gamma)(y/\mu-1/n).
\end{equation}
When \(y\ge12/n\), \(y/\mu-1/n\ge y/12\). By \(\gamma\le21/25\), \(B_{n,2}'(x(y))\ge y/63\). On \(0\le x<n\), the binomial formula for this derivative is bounded above by \(5\exp[-(9/10)(1-2/n)x]\), using \(1-x/n\le e^{-x/n}\) and the bound on \((1+u)e^{-u}\). Hence \(x(y)\le [10n/(9(n-2))]\log(315/y)\le(6/5)\log(315/y)\). When \(0<y<12/n\), \eqref{eq:Q6} instead bounds \(x(y)\le x_0\le[10n/(9(n-1))]\log(105(n-2)/8)\). This is at most \((6/5)\log(315/y)\) since \(105(n-2)/8<315n/12\). The estimate is immediate at levels \(y\le1\) with \(x(y)=0\), proving the rate bounds in Theorem~\ref{thm:finite}.
\section{An exponential estimate.}\label{app:elementary}
For \(q\ge0\) the maximum of \((1+q)e^{-q/10}\) is \(10e^{-9/10}<5\), attained at \(q=9\). The strict inequality follows from \(e^{9/10}\ge1+9/10+(9/10)^2/2>2\). It follows that \((1+q)e^{-q}\le5e^{-9q/10}\), the bound used in \eqref{eq:Q6}.
\section{First-order estimates.}\label{app:correction}
\subsection{Offline-matched discretization of a fixed profile.}\label{app:fixed}
Fix a limit profile from Appendix~\ref{app:compact}. Set \(x(y)=0\) for \(y\ge1\) and define \(G(0)=D+\int_0^\infty x(y)\,dy\), which is finite by \eqref{eq:H7}. For each \(n\ge2\), let \(z_n(y)\) solve \(B_{n,2}(z_n(y))=P_2(x(y))\) for \(y>0\). The function \(z_n/n\), extended to zero by its right limit, is the tail of a law on \([0,1]\) by monotonicity and continuity of the inverse. Use this law for the ordinary component of \eqref{eq:H1}, with \(z_n\) in place of \(x_n\) and unchanged \(D\). Its generalized offline value is exactly \(\mathcal H=1\).

For every \(y>0\),
\begin{equation}\label{eq:H8}
n(1-e^{-x(y)/n})\le z_n(y)\le x(y),\qquad
0\le n(x(y)-z_n(y))\le x(y)^2/2 .
\end{equation}
Splitting a Poisson count of mean \(x(y)\) into \(n\) cells yields \(P_2(x(y))\ge B_{n,2}(n(1-e^{-x(y)/n}))\). Inverting \(B_{n,2}\) gives the lower bound. For the upper bound when \(x(y)\le n\), a Bernoulli variable of mean \(p\) gives a greater or equal expected capped count than a Poisson variable of the same mean when added to any independent count. Indeed for every fixed count \(q\) the function \(f(i)=\min(q+i,2)\) satisfies \(f(i)\le f(0)+i(f(1)-f(0))\) for all integers \(i\ge0\), with equality at \(i=0,1\). Replace each of the \(n\) variables in turn to obtain \(B_{n,2}(x(y))\ge P_2(x(y))\). If \(x(y)>n\), the upper bound follows from \(z_n(y)\le n\). The final bound follows from \(e^{-a}\le1-a+a^2/2\) for \(a\ge0\).

For each fixed \(y>0\) with \(x(y)>0\), \eqref{eq:H8} implies \(z_n(y)\to x(y)\). Taylor expansion of the explicit kernel yields \(n(B_{n,2}(z)-P_2(z))\to z^3e^{-z}/2\) locally uniformly, as shown in Appendix~\ref{app:vary}. With \(B_{n,2}(z_n)=P_2(x)\), the mean-value theorem for \(P_2\) yields \(n(x(y)-z_n(y))\to C(x(y))\), with \(C(z)=z^3/[2(1+z)]\). This holds also at \(x(y)=0\) because both terms are zero. By \eqref{eq:H7} and \eqref{eq:H8}, the convergence holds in the integral of the absolute difference on \((0,\infty)\). Put \(G_n(z)=D+\int_z^\infty z_n(y)\,dy\) and \(Q(z)=\int_z^\infty C(x(y))\,dy\) for \(z\ge0\). The resulting convergence is
\begin{equation}\label{eq:H9}
\sup_{z\ge0}\left|n(G(z)-G_n(z))-Q(z)\right|\ \longrightarrow\ 0 .
\end{equation}

Define \(J(t)=\bigl(\begin{smallmatrix}-r_1(t)&0\\r_2(t)&-r_2(t)\end{smallmatrix}\bigr)\), \(r_j(t)=x(d_j(t))\) for \(t>0\), and \(S_j(t)=r_j(t)d_j'(t)/2-Q(d_j(t))\). The bounds \(d_j(t)\ge b_0t^2\) and \eqref{eq:H7} give \(r_j(t)=O(1+\log(1/t))\). Each \(d_j'\) is bounded by \(G(0)\), so all entries of \(J,S\) are integrable. Let \(e\) be the continuous solution with \(e(0)=0\) of \(e'=Je+S\) almost everywhere. Integrating factors give this solution successively for coordinates \(1,2\), and show uniqueness.

To prove the first-order comparison, put \(h=1/n\), \(t_i=ih\), \(w_i=(\widehat V_1(i),\widehat V_2(i))\), and \(a_i=(w_i-u(t_i))/h\). The grid update \(v_j\mapsto v_j+hG_n(v_j-v_{j-1})\), with \(v_0=0\), is nonexpansive in the sup norm. To see this, extend \(G_n\) to the real line as \(D+n\mathbb E(Y-z)^+\) for the calibrated mark \(Y\). Between two vectors, the difference in each coordinate after the update is \((1-hb_j)\Delta_j+hb_j\Delta_{j-1}\), where \(b_j\) is a secant of \(-G_n\) in \([0,n]\) and \(\Delta_0=0\). Put \(A_0=\int_0^\infty x(y)^2\,dy/2\). By \eqref{eq:H8}, the field discrepancy is at most \(h A_0\). The function \(T_j(t)=G(d_j(t))\) is continuous and nonincreasing on \([0,1]\), including at zero by \eqref{eq:H7}, and \(u_j(t)=\int_0^t T_j(s)\,ds\). Thus the discrepancy between one Euler step with \(G\) and the exact increment of \(u_j\) is between zero and \(h[T_j(t_i)-T_j(t_{i+1})]\). Nonexpansiveness and summation yield
\begin{equation}\label{eq:H10}
\|a_i\|_\infty\le t_i A_0+\sum_{j=1}^2[T_j(0)-T_j(t_i)] .
\end{equation}
In particular the \(a_i\) are uniformly bounded, and the bound tends to zero as \(t_i\downarrow0\).

On a fixed interval \([\delta,1]\), \(\delta>0\), the finite thresholds converge uniformly to the exact ones by \eqref{eq:H10}, and are bounded away from zero for large \(n\). For each grid step form \(J_h\) from the two secant rates of \(-G_n\) between the thresholds of \(w_i\) and \(u(t_i)\), using \(z_n\) at equality. This gives a piecewise constant matrix with the same shape as \(J\). By \eqref{eq:H8} and continuity of \(x\) at \(d_j(t)\) for almost every \(t\), \(J_h\to J\) in the integral of the absolute differences on \([\delta,1]\). The coefficient of \(h\) in the divided error update \(a_{i+1}= (I+hJ_h)a_i+hS_h\) is exactly
\[
(S_h)_j = \frac{hT_j(t_i)-\int_{t_i}^{t_{i+1}}T_j(s)\,ds}{h^2}
-\frac{G(d_j(t_i))-G_n(d_j(t_i))}{h}.
\]
The first term equals \(-h^{-2}\int_{t_i}^{t_{i+1}}(t_{i+1}-s)T_j'(s)\,ds\). On \([\delta,1]\) the derivatives are bounded and their almost-everywhere representatives \(-r_j d_j'\) are continuous at all times where \(x\) is continuous at \(d_j\). Therefore the first term tends almost everywhere and in integral to \(r_j d_j'/2\). The second term tends to \(Q(d_j(t))\) in integral by \eqref{eq:H9} and continuity of \(Q,d_j\). This proves integral convergence of \(S_h\) to \(S\) on \([\delta,1]\).

For \(i\) with \(t_i\ge\delta\), subtract the exact integral step for \(e\) from the grid update. The sum of the absolute local discrepancies tends to zero, bounded by the integrals of \(\|J_h-J\|\sup_t\|e(t)\|\), \(\|S_h-S\|\), and \(\|J(t)\|\|e(t)-e(t_i)\|\). The last integral tends to zero by uniform continuity of \(e\). Each matrix \(I+hJ_h\) is nonexpansive by the earlier secant argument. Starting at the first grid point \(t_i\ge\delta\), the error at time one is thus at most \(\|a_i-e(t_i)\|\) plus a term tending to zero at fixed \(\delta\). Now let \(\delta\downarrow0\) and use \eqref{eq:H10} and \(e(0)=0\). This proves for each fixed sharp limit profile that
\begin{equation}\label{eq:H11}
\widehat V_j(n)=\mathcal U_j(x,D)+e_j(1)/n+o(1/n),\qquad j=1,2 .
\end{equation}
The nonincreasing tail \(C(x(y))\) gives a rate measure \(\nu_C\) on positive values by the construction in Appendix~\ref{app:ode} on each interval bounded away from zero. It is supported on the ordinary mark support, since \(C(x)\) is constant on any interval of constant \(x\). It has finite first moment \(\int_0^\infty C(x(y))\,dy\) by \eqref{eq:H7}. Integrating the identity for \(A(v)\) against \(\nu_C\) and interchanging nonnegative integrals proves
\[
\int_0^1\sum_{j=1}^2 w_j(t)Q(d_j(t))\,dt
=\beta_2\int_0^\infty P_2'(x(y))C(x(y))\,dy
=\frac{\beta_2}{2}\int_0^\infty x(y)^3e^{-x(y)}\,dy .
\]
The weights from Appendix~\ref{app:log} are the backwards solution for \(J\). Multiplying \(e'=Je+S\) by these weights and integrating with \(e(0)=0\) therefore gives
\begin{equation}\label{eq:H12}
2e_2(1)=\int_0^1\sum_{j=1}^2 w_j(t)r_j(t)d_j'(t)\,dt
-\beta_2\int_0^\infty x(y)^3e^{-x(y)}\,dy .
\end{equation}
\subsection{The lower bound along varying profiles.}\label{app:vary}
Take any sequence of admissible laws and horizons tending to infinity whose ratios tend to \(\beta\). Pass to a subsequence as in Appendix~\ref{app:compact}. Write \((x_n,D_n)\) for the normalized capped finite profiles and \((x,D)\) for their sharp limit. Thus \(D_n\to D\), the ordinary tails are bounded by \(n\), supported in \([0,1]\), and bounded uniformly in \(n\) at each fixed positive level. They converge almost everywhere to \(x\), which is continuous on \((0,\infty)\) by Appendix~\ref{app:variations}. We have \(\widehat H_n=1\) and \(\widehat V_2(n)\le V_2(n;F)/H_2(n;F)\). In this appendix compare each finite profile with the Poisson profile of \textbf{the same tail rate} \(x_n\) and the same rare-reward term \(D_n\). Denote its offline value by \(\mathcal H_n=D_n+\int_0^1P_2(x_n(y))\,dy\) and its online trajectories by \(u_{n,j}(t)\) for \(0\le t\le1\). By Appendix~\ref{app:ode}, \(u_{n,2}(1)\ge\beta\mathcal H_n\).

Put \(h=1/n\), \(t_i=ih\). Write \(v_{n,i,j}=\widehat V_j(i)\) for the finite trajectories, \(G_n(z)=D_n+\int_z^\infty x_n(y)\,dy\) for \(z\ge0\), and \(d_{n,j}=u_{n,j}-u_{n,j-1}\) with \(u_{n,0}=0\). Then \(u_{n,j}'=G_n(d_{n,j})\) and the finite trajectories are explicit Euler iterates for this equation. The finite-rate equation follows from \eqref{eq:H2} by letting the shift tend to zero, using the Lipschitz bound \(n\) for this fixed profile. Each \(d_{n,j}\) is nonnegative and nondecreasing, and \(d_{n,2}\le d_{n,1}\). These properties hold for the approximating ordinary Poisson processes, by Appendix~\ref{app:ode}, and pass to the limit in Appendix~\ref{app:ode}. Hence \(T_{n,j}:=G_n(d_{n,j})\) is nonincreasing. For every \(0\le i<n\), the vector of Euler defects \(\ell_{n,i}\) has nonnegative entries, where
\begin{equation}\label{eq:I2}
\ell_{n,i,j}=hT_{n,j}(t_i)-\int_{t_i}^{t_{i+1}} T_{n,j}(s)\,ds .
\end{equation}

Both \(u_{n,j}(t)\to u_j(t)\) uniformly on \([0,1]\) and \(v_{n,i,j}-u_j(t_i)\to0\) uniformly in \(i\). For the first assertion, shift the ordinary marks down by \(a>0\) and floor them at zero. The change is at most \(ja\), uniformly in duration, by Appendix~\ref{app:ode}. At fixed \(a\) the shifted fields converge uniformly on nonnegative thresholds by \(|D_n-D|+\int_a^1|x_n-x|\to0\), and their Lipschitz bounds are uniformly finite since \(x_n(a)\) is bounded. The integral error estimate of Appendix~\ref{app:ode} gives uniform trajectory convergence for the shifted profiles. Let \(a\downarrow0\). The same shift bounds and the Euler error estimate in the proof of \eqref{eq:H3} give the second assertion. In that estimate the bound at any grid time is at most the bound obtained by summing all \(n\) errors, and the finite shift bound holds with budget \(j\) at every grid time.

For any \(a>0\), the monotonicity of the tails and continuity of the limit give uniform convergence \(x_n\to x\) on \([a,2]\). In detail, points of almost-everywhere convergence can be chosen on either side of every point of this interval, including its endpoints if the enclosing interval is extended to \([a/2,3]\). Use a finite partition by such points with oscillation of \(x\) at most \(\epsilon\) on each partition interval. At sufficiently large \(n\), the endpoint errors are at most \(\epsilon\), and monotonicity bounds the error between endpoints by \(2\epsilon\). The tails all vanish above one. On \([\delta,1]\) for any \(\delta>0\), both limiting thresholds are bounded below by a positive constant from Appendix~\ref{app:log}. The uniform trajectory convergence, uniform tail convergence on positive intervals and the field formula now give \(d_{n,j}'\to d_j'\) uniformly on \([\delta,1]\).

Let \(E_{n,i}=v_{n,i}-u_n(t_i)\) be the two-coordinate error. Subtract the recursions to obtain
\begin{equation}\label{eq:I3}
E_{n,i+1}=M_{n,i}E_{n,i}+\ell_{n,i},\qquad
M_{n,i}=I+h\begin{pmatrix}-q_{n,i,1}&0\\q_{n,i,2}&-q_{n,i,2}\end{pmatrix},
\end{equation}
where \(q_{n,i,j}\) is the secant slope of \(-G_n\) between the finite and Poisson thresholds at \(t_i\), or \(x_n\) evaluated at that threshold in case of equality (use its right limit at zero). Each slope lies in \([0,n]\). Consequently \(M_{n,i}\) has nonnegative entries and row sums at most one. By \eqref{eq:I2} and \(E_{n,0}=0\), the errors are componentwise nonnegative. For fixed \(\delta\in(0,1)\), replace the error at index \(i_0=\lceil n\delta\rceil\) by zero and keep the same matrices and forcing thereafter. The resulting last error is a componentwise lower bound for \(E_{n,n}\).

On these retained steps, the secants converge uniformly to \(r_j(t_i)\): if the thresholds differ, the slope is an average of \(x_n\) over the interval between them, which shrinks uniformly to \(d_j(t_i)\) in a compact positive interval. Also, uniformly over the retained steps,
\begin{equation}\label{eq:I4}
\frac{\ell_{n,i,j}}{h^2}-\frac12 r_j(t_i)d_j'(t_i)\longrightarrow0 .
\end{equation}
Indeed \(T_{n,j}(t_i)-T_{n,j}(s)=\int_{d_{n,j}(t_i)}^{d_{n,j}(s)}x_n(y)\,dy\) for \(t_i\le s\le t_{i+1}\). On this interval the integrand differs uniformly from \(r_j(t_i)\) by a quantity tending to zero. The integration length differs from \((s-t_i)d_j'(t_i)\) by \((s-t_i)\) times a quantity tending uniformly to zero, by the derivative convergence and continuity of \(d_j'\) away from zero. Integrate in \(s\) to obtain \eqref{eq:I4}.

After dividing by \(h\), the retained recursion converges at time one to the solution of \(f'=Jf+R\), \(f(\delta)=0\), where \(J\) is from Appendix~\ref{app:fixed}, and \(R_j=r_jd_j'/2\). To see this, the initial exact solution at \(t_{i_0}\) tends to zero. The exact integral step differs from the scaled recursion on the exact solution by \(h\epsilon_n\) in sup norm, for a common \(\epsilon_n\to0\), by \eqref{eq:I4}, the matrix coefficient convergence and uniform continuity of \(J,f,R\) on \([\delta,1]\). The row-sum bound gives a total error at most the initial discrepancy plus \(\epsilon_n\). Pairing the linear equation with the backward weights of Appendix~\ref{app:log} yields
\begin{equation}\label{eq:I5}
\liminf_n n\bigl(\widehat V_2(n)-u_{n,2}(1)\bigr)
\ge \frac12\int_\delta^1\sum_{j=1}^2 w_jr_jd_j'\,dt .
\end{equation}
Let \(\delta\downarrow0\). The integrand is nonnegative and integrable by \eqref{eq:H7} and the threshold bounds. No control of the scaled Euler defect at times tending to zero is needed for this lower bound.

For the offline term, the explicit kernel gives, uniformly for \(z\) in each fixed compact subinterval of \([0,\infty)\),
\[
n\bigl(B_{n,2}(z)-P_2(z)\bigr)\longrightarrow z^3e^{-z}/2 .
\]
Indeed, \((1-z/n)^{n-1}=e^{-z}[1+(z-z^2/2)/n+O(n^{-2})]\), by expanding the logarithm before exponentiating, with a uniform remainder on the subinterval. Multiply by \(2+z-2z/n\) and subtract from two to get the stated limit. On the full range \(0\le z\le n\) for \(n\ge80\), the rescaled difference lies in \([0,4/3]\), by the capped-count comparison in \eqref{eq:H8} and Appendix~\ref{app:twochoice}. Dominated convergence therefore gives
\begin{equation}\label{eq:I6}
\lim_n n(\widehat H_n-\mathcal H_n)=\frac12\int_0^1 x(y)^3e^{-x(y)}\,dy .
\end{equation}
Using \(u_{n,2}(1)\ge\beta\mathcal H_n\), subtract \(\beta\) times \eqref{eq:I6} from \eqref{eq:I5} with \(\delta\downarrow0\). The resulting difference equals the coefficient in \eqref{eq:coeffintegral}. Thus
\begin{equation}\label{eq:I7}
\liminf_n n\bigl(\widehat V_2(n)-\beta\widehat H_n\bigr)\ge e_2(1)
\end{equation}
along the extracted subsequence.
\subsection{Every normalized minimizer arises by compact extraction.}\label{app:allsharp}
Let \(\mathscr E\) be the set of all profiles extracted in Appendix~\ref{app:compact}. That argument shows \(\varnothing\ne\mathscr E\subseteq\mathscr S\). Fix \((x,D)\in\mathscr S\). Choose \(M\ge1\) with \(x=0\) on \([M,\infty)\). At horizon \(n\) choose a bounded ordinary mark \(Y_n\) with tail \(\Pr(Y_n>y)=\min(x(y),n)/n\) for \(y>0\), extended to zero by its right limit. This law exists by right continuity and monotonicity. Use \(D\) as the rare-reward term in \eqref{eq:H1}. Write \(J_n\) for this generalized finite profile's offline value and \(v_{n,j}(m)\) for its values. The pointwise bound \(\min(x(a),n)\le x(a)\) and \eqref{eq:H3} give
\[
 J_n\longrightarrow 1,\qquad v_{n,j}(n)\longrightarrow\mathcal U_j(x,D).
\]
For each \(n\), choose \(L_n>\max(M+1,n)\) sufficiently large that the ordinary finite law \(F_n\) obtained by replacing \(Y_n\) by \(L_n\) with independent probability \(D/(nL_n)\) satisfies
\[
 |H_2(n;F_n)-J_n|\le 1/n,\qquad
 |V_j(n;F_n)-v_{n,j}(n)|\le 1/n\quad(j=1,2).
\]
The convergence in Section~\ref{sec:profiles} justifies this choice separately for each \(n\). Since \(J_n\to1\), omit any initial laws of zero mean. Then \(V_2(n;F_n)/H_2(n;F_n)\to\beta\).

Set \(c_n=V_1(n-1;F_n)\) and \(c=\mathcal U_1(x,D)\). By the Bellman recursion and \eqref{eq:H1},
\[
 0\le V_1(n;F_n)-c_n\le \mathbb E_{F_n}X
 \le \frac{D+\int_0^M \min(x(y),n)\,dy}{n}=o(1).
\]
For the last equality apply dominated convergence to \(\min(x(y),n)/n\), which is bounded by one and tends to zero for all \(y>0\). Hence \(c_n\to c\). We have \(c\ge\beta/2>0\) since \(u_2-u_1\le u_1\) in Appendix~\ref{app:ode}. Eventual bounds \(c_n\le M+1<L_n\) follow from \(c=\mathcal U_1\le\mathcal U_2=\beta<1\).

Before normalization, the cap reduction of \(F_n\) in \eqref{eq:H1} has rare reward
\[
 D_n'=(1-D/(nL_n))\int_{c_n}^{M}\min(x(y),n)\,dy+D(1-c_n/L_n),
\]
with the integral defined as zero if \(c_n\ge M\). For \(0<y<c_n\) the ordinary reduced tail rate is
\[
 x_n'(y)=(1-D/(nL_n))\min(x(y),n)+D/L_n ,
\]
and it is zero for \(y\ge c_n\). Thus \(D_n'\to D+\int_c^\infty x(y)\,dy\) and \(x_n'(y)\to x(y)\mathbf 1_{\{y<c\}}\) for every \(y>0\) other than \(c\). The first convergence uses \(c_n\ge c/2\) eventually, on which range \(x(y)\le x(c/2)<\infty\). The unnormalized reduced offline values \(J_n'\) converge by bounded convergence of their capped-count integrands on \([0,M+1]\). The limit is
\[
1+\int_c^\infty [x(y)-P_2(x(y))]\,dy .
\]
The reduced online value equals \(V_2(n;F_n)\) and the reduced ratio is at least \(\gamma(2,n)\) by Section~\ref{sec:profiles}. Since \(V_2(n;F_n)\to\beta>0\) and \(\gamma(2,n)\to\beta\), it follows that \(\lim_n J_n'\le1\). For \(s\ge0\), \(s-P_2(s)\) equals \(\mathbb E(\operatorname{Pois}(s)-2)^+\), strictly positive for \(s>0\). It follows that \(x=0\) almost everywhere above \(c\), hence everywhere on \([c,\infty)\) by right continuity. In particular \(J_n'\to1\) and \(D_n'\to D\).

Normalize by dividing the reduced marks and \(D_n'\) by \(J_n'\). The new tail at \(y>0\) is \(x_n'(J_n' y)\), which converges to \(x(y)\) at all continuity points of \(x\) other than \(c\). Indeed at \(y<c\) one can squeeze \(J_n' y\) between two fixed positive arguments tending to \(y\) from opposite sides, both below \(c\), and use monotonicity and the pointwise limits there. At \(y>c\) the tails eventually vanish. Monotonicity gives at most countably many discontinuities. Thus the resulting normalized profiles converge in exactly the sense of Appendix~\ref{app:compact}, and \((x,D)\in\mathscr E\). This proves \(\mathscr E=\mathscr S\).

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}